\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{neelink}{HTML}{1F5AA6}
\definecolor{neelfill}{HTML}{DCEAF7}
\definecolor{curieink}{HTML}{B8560C}
\definecolor{curiefill}{HTML}{FDECE0}
\definecolor{kondoink}{HTML}{5B3A82}
\definecolor{kondofill}{HTML}{EEE7F5}
\definecolor{accentink}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Electron-Mediated N\'eel Order and Singlet Insulator Gaps\\[0.14em]
  in Pure Half-Filled Kondo Lattices}
\newcommand{\pdfpapertitle}{Electron-Mediated Neel Order and Singlet Insulator Gaps in Pure Half-Filled Kondo Lattices}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Strong-coupling Kondo singlet gaps, weak-coupling RKKY Neel long-range order, and finite-temperature transition bounds in half-filled Kondo lattices},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{kondothm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{kondorem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{kondothm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{kondorem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\hc}{\mathrm{hc}}
\newcommand{\cub}{\mathrm{cub}}
\newcommand{\rkky}{\mathrm{RKKY}}
\newcommand{\can}{\mathrm{can}}
\newcommand{\gr}{\mathrm{grand}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.2pt}{17.4pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In the pure half-filled spin-\(1/2\) Kondo lattice, localized moments carry no direct Heisenberg exchange (\(J_H = 0\)) and interact solely through an on-site antiferromagnetic coupling \(g > 0\) to itinerant electrons with centered on-site Hubbard repulsion \(u \ge 0\). Doniach's scenario predicts a competition between a strong-coupling Kondo singlet insulator and weak-coupling Ruderman--Kittel--Kasuya--Yosida (RKKY) antiferromagnetism driven entirely by conduction electrons at the \(O(g^2)\) energy scale, yet proving both regimes on the same microscopic Hamiltonian without direct spin exchange, large-\(N\), or mean-field limits has remained open. Here we establish both regimes unconditionally on two bipartite nodal semimetals: the two-dimensional zero-flux honeycomb lattice and the three-dimensional \(\pi\)-flux cubic lattice, where the vanishing density of states at half filling suppresses Fermi-surface nesting singularities while preserving an \(O(1)\) short-range antiferromagnetic RKKY exchange bubble. At strong coupling (\(g \ge 9\) on the honeycomb lattice and \(g \ge 18\) on the \(\pi\)-flux cube, for all \(u \ge 0\)), a local real similarity transformation proves a unique half-filled spin-singlet ground state on every finite torus with volume-independent neutral and charge gaps, a grand-canonical chemical-potential incompressibility plateau, and vanishing long-distance spin correlations. At weak coupling on the honeycomb lattice (\(u = 0\), \(0 < g \le 2^{-22}\)), combining nonperturbative interacting spin-response bounds, reflection positivity for both the induced RKKY kernel and a two-time interacting fermionic transfer family, and certified mode summations proves zero-temperature long-range N\'eel order in every subsequential thermodynamic ground-state limit, unconditionally separating the two zero-temperature Doniach phases on the same Hamiltonian. On the \(\pi\)-flux cubic lattice at sufficiently small \(g > 0\), canonical and grand-canonical free energy densities coincide in the thermodynamic limit and the resulting spontaneous staggered magnetization persists throughout \(0 < T \le g^2/160\), both at \(u = 0\) and under finite Hubbard repulsion \(0 \le u \le g/8\). Conversely, a mesh-uniform discrete imaginary-time Wick and auxiliary-fermion expansion with centered half-filled cancellations rules out ordering above \(O(g^2)\) temperatures, confining the upper ordering threshold to the two-sided RKKY scaling window \(g^2/160 \le T_c(g, u) \le 2^{51} g^2\) at \(u = 0\) and \(g^2/160 \le T_c(g, u) \le 2^{59} g^2\) under repulsion, while suppressing normalized localized-spin fluctuations for every bounded spatial profile (\(\abs{f_i} \le 1\)) in both ensembles and enforcing a sitewise grand-canonical Curie response bound for fields \(0 < b \le 2^{23} g T\). All theorems are proved from first principles and mechanically verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The competition between local Kondo singlet screening~\cite{Kondo1964,Yosida1966} and electron-mediated Ruderman--Kittel--Kasuya--Yosida (RKKY) magnetic exchange~\cite{Ruderman1954,Kasuya1956,Yosida1957} lies at the foundation of heavy-fermion physics and correlated quantum magnetism. Doniach~\cite{Doniach1977} framed this competition as a phase diagram governed by the dimensionless Kondo coupling \(g = J_K / t\): at strong coupling, each localized spin-\(1/2\) moment binds an itinerant electron into a nonmagnetic singlet, opening both spin and charge gaps at half filling (a Kondo singlet insulator~\cite{Lacroix1979,Tsunetsugu1997RMP,Zheng2003}); at weak coupling, virtual particle-hole excitations of the conduction band mediate an indirect intersite spin interaction of scale \(O(g^2)\) that favors long-range antiferromagnetic (N\'eel) order. Sign-problem-free auxiliary-field quantum Monte Carlo (QMC) simulations have mapped this transition in two dimensions on both square and honeycomb lattices~\cite{Assaad1999,Capponi2001,Sato2018,Raczkowski2022}, while two-orbital ultracold alkaline-earth atoms in optical lattices provide a promising experimental platform for realizing the pure Kondo lattice Hamiltonian~\cite{Gorshkov2010}, with spin-exchange dynamics between itinerant and localized \({}^{171}\mathrm{Yb}\) atoms observed in one-dimensional tubes~\cite{Ono2021}.

From the standpoint of mathematical physics, however, establishing both sides of the Doniach phase diagram on a single pure Kondo lattice Hamiltonian, with zero direct Heisenberg exchange between localized spins (\(J_H = 0\)), presents severe structural obstacles. On finite connected bipartite lattices at half filling, particle-hole spin-reflection positivity (building on Lieb's Hubbard theorem~\cite{Lieb1989} and early periodic Anderson and Kondo--Hubbard analyses~\cite{Ueda1992,Yanagisawa1995}) shows that for every \(g > 0\) and \(u \ge 0\) the ground state is a unique spin singlet with staggered finite-volume spin correlation signs~\cite{Shen1996,Tsunetsugu1997,Miyao2021}, but those arguments do not control the thermodynamic limit of either the spectral gap or long-distance magnetic correlations. At strong coupling, proving a volume-independent gap down to realistic exchange ratios \(g = O(Z)\) requires controlling noncommuting fermionic hopping across the full eight-state local Fock space~\cite{Kirkwood1983,Yarotsky2006,Bravyi2008}. At weak coupling, the situation is far harder: because localized spins have no bare interaction of their own, standard reflection-positivity infrared bounds~\cite{Frohlich1976,Dyson1978,Frohlich1978,Kennedy1988AF} cannot be applied directly to the spin sector without first controlling the nonperturbative feedback of the interacting conduction electrons, while any proof of a finite-temperature transition scale \(T_c \asymp g^2\) must additionally rule out spontaneous ordering at all temperatures above \(C g^2\) rather than merely at \(O(1)\) temperatures set by the electronic bandwidth.

In this paper, we resolve both regimes rigorously on the exact same microscopic half-filled spin-\(1/2\) Kondo lattice Hamiltonian (with \(J_H = 0\) and hopping magnitude \(t = 1\)),
\begin{equation}\label{eq:intro-H}
  H(o, J, g, u)
  = -\sum_{i,j \in V} \sum_{\sigma \in \{\uparrow, \downarrow\}}
      J_{ij}\, c_{i\sigma}^\dagger c_{j\sigma}
    + \sum_{i \in V} \left(
        g\, \mathbf{s}_i \cdot \mathbf{S}_i
        + \frac{u}{2}\, (n_i - 1)^2
      \right),
\end{equation}
acting on two bipartite periodic lattice families: the two-dimensional zero-flux honeycomb lattice \(\Lambda_L^{\hc}\) (cell period \(L+3\)) and the three-dimensional \(\pi\)-flux cubic lattice \(\Lambda_m^{\cub}\) (period \(4m+6\), realizing Lieb's optimal half-filled flux phase for the hopping band~\cite{Lieb1994,Macris1996}). Here \(u \ge 0\) is the standard particle-hole symmetric Hubbard repulsion strength, since \(\frac{u}{2}(n_i - 1)^2 = u(n_{i\uparrow} - \frac{1}{2})(n_{i\downarrow} - \frac{1}{2}) + \frac{u}{4}\). Both lattice families have nodal semimetallic free bands (Dirac points on the honeycomb lattice and a nodal cubic \(\pi\)-flux dispersion without Fermi-surface nesting~\cite{Huang2020}) that keep the one-body resolvent column norms bounded uniformly on \(\Lambda_m^{\cub}\) and at worst logarithmically in the thermodynamic regime \((L+3) s \ge 4000\) on \(\Lambda_L^{\hc}\) (even along torus sequences passing through Dirac points, where naive static RKKY sums encounter zero-mode subtleties~\cite{Bunder2009}), while generating nonnegative staggered RKKY exchange across all pairs of sites that is strictly positive on every nearest-neighbor bond.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.75,6.45);

  \fill[neelfill]
    (1.15,0.95) -- (1.15,1.017) -- (3.558,2.417) -- (3.558,0.95) -- cycle;

  \fill[neelink,fill opacity=0.14]
    (1.15,0.95) -- (1.15,1.017) -- (2.698,1.917) -- (2.698,0.95) -- cycle;

  \fill[curiefill]
    (1.15,6.45) -- (1.15,2.475) -- (3.558,3.875) -- (3.558,6.45) -- cycle;
  \fill[curiefill,fill opacity=0.45]
    (3.558,6.45) -- (3.558,4.700) -- (5.665,5.925) -- (8.926,5.925) -- (8.926,6.45) -- cycle;

  \draw[neelink,line width=1.25pt] (1.15,1.017) -- (3.558,2.417);
  \draw[neelink,densely dotted,line width=0.8pt] (3.558,0.95) -- (3.558,2.417);
  \fill[neelink] (3.558,2.417) circle (1.7pt);

  \draw[curieink,line width=1.25pt] (1.15,2.475) -- (3.558,3.875);
  \draw[curieink,densely dotted,line width=0.7pt] (3.558,3.875) -- (3.558,6.45);
  \fill[curieink] (3.558,3.875) circle (1.7pt);

  \draw[accentink,densely dashed,line width=1.05pt] (1.15,2.675) -- (2.698,3.575);
  \draw[accentink,densely dotted,line width=0.7pt] (2.698,0.95) -- (2.698,3.575);
  \fill[accentink] (2.698,3.575) circle (1.7pt);

  \draw[curieink,dash dot,line width=0.95pt] (3.558,4.700) -- (5.665,5.925) -- (8.926,5.925) -- (8.926,6.45);

  \node[anchor=west,font=\scriptsize\bfseries,text=curieink,align=left] at (1.21,5.58)
    {Curie paramagnet};
  \node[anchor=west,font=\scriptsize,text=curieink,align=left] at (1.21,5.08)
    {\(m = 0\)\\[-1pt]\(\abs{\langle S_i^z\rangle_b}{\le}256b/T\)};

  \node[anchor=west,font=\scriptsize,text=curieink] at (5.82,6.13)
    {\(m = 0\) (\(T \ge 512\))};

  \node[anchor=west,font=\scriptsize,text=subgray,align=left] at (3.76,3.10)
    {\(T_c(g,u)\) corridor\\[-1pt]\([g^2/160,\; 2^{51} g^2]\) (\(u{=}0\))\\[-1pt]\([g^2/160,\; 2^{59} g^2]\) (\(u{\le}g/8\))};
  \draw[subgray,->,line width=0.55pt] (3.70,3.12) -- (3.06,2.92);

  \node[anchor=west,font=\scriptsize\bfseries,text=neelink,align=left] at (3.76,1.62)
    {RKKY N\'eel\\[-1pt]\(m \ge 0.00012\)};
  \draw[neelink,->,line width=0.55pt] (3.70,1.62) -- (3.18,1.62);

  \draw[curieink,line width=1.25pt] (5.75,5.15) -- (6.20,5.15);
  \node[anchor=west,font=\scriptsize] at (6.28,5.15) {\(2^{51} g^2\) (\(u{=}0,\ g{\le}2^{-62}\))};

  \draw[accentink,densely dashed,line width=1.05pt] (5.75,4.78) -- (6.20,4.78);
  \node[anchor=west,font=\scriptsize] at (6.28,4.78) {\(2^{59} g^2\) (\(u{\le}g/8,\ g{\le}2^{-72}\))};

  \draw[curieink,dash dot,line width=0.95pt] (5.75,4.41) -- (6.20,4.41);
  \node[anchor=west,font=\scriptsize] at (6.28,4.41) {\(2^{84} g^2\) / \(512\) (\(m{=}0\))};

  \draw[neelink,line width=1.25pt] (5.75,4.04) -- (6.20,4.04);
  \node[anchor=west,font=\scriptsize] at (6.28,4.04) {\(g^2/160\) (ordered)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.36) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.75,6.45);

\foreach \lg in {-80,-60,-40,-20,0} {
  \pgfmathsetmacro{\xx}{1.15+0.086*(\lg+90)}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.45) -- (\xx,6.32);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lg\)};
}
\foreach \lg in {-90,-70,-50,-30,-10,10} {
  \pgfmathsetmacro{\xx}{1.15+0.086*(\lg+90)}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.45) -- (\xx,6.38);
}
\node[font=\footnotesize] at (5.45,0.28) {Exchange coupling \(\log_2 g\)};

\foreach \lT in {-180,-140,-100,-60,-20,20} {
  \pgfmathsetmacro{\yy}{0.95+0.025*(\lT+190)}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.75,\yy) -- (9.62,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\lT\)};
}
\foreach \lT in {-160,-120,-80,-40,0} {
  \pgfmathsetmacro{\yy}{0.95+0.025*(\lT+190)}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.75,\yy) -- (9.68,\yy);
}
\node[font=\footnotesize,rotate=90] at (0.14,3.70) {Temperature \(\log_2 T\)};

\begin{scope}[shift={(10.35,0.95)}]
  \node[anchor=north west,font=\footnotesize\bfseries] at (0.0,5.50) {(b)};

  \node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.74,5.36)
    {Honeycomb (\(T = 0\))};
  \begin{scope}[shift={(2.15,4.42)}]
    \def\r{0.62}
    \foreach \k in {0,...,5} {
      \pgfmathsetmacro{\ang}{60*\k}
      \coordinate (H\k) at ({\r*cos(\ang)},{\r*sin(\ang)});
    }
    \fill[neelfill,fill opacity=0.45] (H0)--(H1)--(H2)--(H3)--(H4)--(H5)--cycle;
    \draw[black!80,line width=0.8pt] (H0)--(H1)--(H2)--(H3)--(H4)--(H5)--cycle;
    \foreach \k in {0,...,5} {
      \pgfmathsetmacro{\ang}{60*\k}
      \draw[black!45,line width=0.65pt] (H\k) -- ({1.26*\r*cos(\ang)},{1.26*\r*sin(\ang)});
    }
    \foreach \k in {0,2,4} {
      \fill[neelink] (H\k) circle (2.1pt);
    }
    \foreach \k in {1,3,5} {
      \draw[neelink,fill=white,line width=0.85pt] (H\k) circle (2.1pt);
    }
    \node[font=\scriptsize,text=neelink] at (0,0) {\(\Phi = 0\)};
  \end{scope}

  \draw[black!75,line width=0.65pt,->] (0.15,3.15) -- (4.20,3.15) node[right,font=\scriptsize] {\(g\)};
  \draw[neelink,line width=2.4pt] (0.15,3.15) -- (1.42,3.15);
  \fill[neelink] (1.42,3.15) circle (1.9pt);
  \draw[kondoink,line width=2.4pt] (2.78,3.15) -- (4.05,3.15);
  \fill[kondoink] (2.78,3.15) circle (1.9pt);
  \node[below=2pt,font=\scriptsize,text=neelink] at (0.80,3.13) {\(u{=}0,\ g{\le}2^{-22}\)};
  \node[above=2pt,font=\scriptsize,text=neelink] at (0.80,3.17) {N\'eel (\(b{\ge}0.0026\))};
  \node[below=2pt,font=\scriptsize,text=kondoink] at (3.42,3.13) {\(u{\ge}0,\ g{\ge}9\)};
  \node[above=2pt,font=\scriptsize,text=kondoink] at (3.42,3.17) {Singlet gap};

  \node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.55,2.40)
    {\(\pi\)-flux cube (\(T = 0\) gap)};
  \begin{scope}[shift={(1.32,0.88)}]
    \coordinate (C000) at (0,0);
    \coordinate (C100) at (0.96,0);
    \coordinate (C010) at (0.40,0.36);
    \coordinate (C110) at (1.36,0.36);
    \coordinate (C001) at (0,0.90);
    \coordinate (C101) at (0.96,0.90);
    \coordinate (C011) at (0.40,1.26);
    \coordinate (C111) at (1.36,1.26);

    \fill[kondofill,fill opacity=0.45] (C000)--(C100)--(C101)--(C001)--cycle;

    \draw[black!85,line width=0.8pt] (C000)--(C100) (C010)--(C110) (C001)--(C101) (C011)--(C111);
    \draw[black!85,line width=0.8pt] (C000)--(C010) (C001)--(C011);
    \draw[accentink,densely dashed,line width=0.9pt] (C100)--(C110) (C101)--(C111);
    \draw[black!85,line width=0.8pt] (C000)--(C001) (C110)--(C111);
    \draw[accentink,densely dashed,line width=0.9pt] (C100)--(C101) (C010)--(C011);

    \foreach \p in {C000,C110,C101,C011} {
      \fill[neelink] (\p) circle (2.1pt);
    }
    \foreach \p in {C100,C010,C001,C111} {
      \draw[neelink,fill=white,line width=0.85pt] (\p) circle (2.1pt);
    }
    \node[anchor=west,font=\scriptsize,text=subgray,align=left] at (1.52,0.68)
      {solid: \(+1\)\\[-1pt]dashed: \(-1\)\\[-1pt]\(\Phi_{\square} = \pi\)};
  \end{scope}

  \draw[black!75,line width=0.65pt,->] (0.15,0.22) -- (4.20,0.22) node[right,font=\scriptsize] {\(g\)};
  \draw[kondoink,line width=2.4pt] (2.40,0.22) -- (4.05,0.22);
  \fill[kondoink] (2.40,0.22) circle (1.9pt);
  \node[below=2pt,font=\scriptsize,text=kondoink] at (3.22,0.20) {\(u{\ge}0,\ g{\ge}18\)};
  \node[above=2pt,font=\scriptsize,text=kondoink] at (3.22,0.24) {Singlet gap};
\end{scope}
\end{tikzpicture}
\caption{Certified Doniach phase structure of the pure half-filled Kondo lattice (\(J_H = 0\)). (a)~Certified strictly positive-temperature regimes in the \((\log_2 g, \log_2 T)\) plane on the \(\pi\)-flux cubic lattice. At \(u = 0\) and \(0 < g \le 2^{-62}\), spontaneous staggered magnetization satisfies \(m(g, 0, T) \ge 0.00012\) for \(0 < T \le g^2/160\) (blue shaded region) and vanishes together with the field-perturbed grand-canonical Curie bound \(\abs{\langle S_i^z\rangle_b} = \abs{\omega_{H - b M(f),\, T}^{\gr}(S_i^z)} \le 256 b/T\) (for \(\abs{f_i} \le 1\), \(0 < b \le 2^{23} g T\)) for \(T \ge 2^{51} g^2\) (darker peach region), trapping the upper endpoint \(T_c(g,0)\) inside the parallel slope-\(2\) corridor \([g^2/160, 2^{51} g^2]\) without assuming uniqueness of a transition; lighter peach indicates the larger-\(g\) extensions \(T \ge 2^{84} g^2\) and \(T \ge 512\) where \(m = 0\) is proved. Under finite repulsion \(0 \le u \le g/8\) (\(0 < g \le 2^{-72}\)), the same lower bound persists while the upper Curie boundary shifts to \(2^{59} g^2\) (dashed red line, endpoint \(g = 2^{-72}\) included). White regions remain open. (b)~Bipartite sublattices (filled versus open circles), zero-temperature honeycomb Doniach axis (\(0 < g \le 2^{-22}\) at \(u = 0\) versus singlet insulator at \(g \ge 9\), \(u \ge 0\)), and the \(\pi\)-flux cubic gauge (solid \(+1\) and dashed \(-1\) bonds yielding flux \(\pi\) on every face) with its zero-temperature singlet insulator threshold \(g \ge 18\), \(u \ge 0\).}
\label{fig:phase-diagram}
\end{figure}

Our main results fall into four interconnected parts, summarized visually in Figure~\ref{fig:phase-diagram}:
\begin{enumerate}
  \item \emph{Strong-coupling Kondo singlet insulator (Section~\ref{sec:strong}).}
  On any finite nonempty graph with zero-diagonal symmetric hopping obeying \(\sum_j J_{ij}^2 \le z\), \(g > 0\), and \(g^2 \ge 27 z\), every half-filled ground state obeys a nonperturbative joint excitation budget controlling charge and triplet densities simultaneously. For arbitrary bounded-degree hopping (\(\sum_j \abs{J_{ij}} \le Z\)), \(u \ge 0\), \(g > 0\), and \(g \ge 155 Z\), a volume-independent real matrix similarity transformation proves uniqueness of the half-filled spin-singlet ground state with neutral-gap lower bound \(d = g - 45 Z\) and charge-gap lower bound \((3d/4 + u/2)\abs{q}\). On the periodic honeycomb and \(\pi\)-flux cubic tori, symmetry-sharpened multiplet estimates bring the threshold down to \(g = 3 Z\): for all \(u \ge 0\), the neutral-gap lower bound is \(d = g - 177/20\) for \(g \ge 9\) on \(\Lambda_L^{\hc}\) and \(d = g - 177/10\) for \(g \ge 18\) on \(\Lambda_m^{\cub}\), accompanied by a grand-canonical chemical-potential plateau \(\abs{\mu} < 3d/4 + u/2\) against arbitrary charge-fluctuating competitors, sitewise singlet weights at least \(13/14\) and \(26/27\), row-wise \(\ell^2\)-summable bulk spin correlations vanishing at infinity, and \(O(R^{-2})\) decay of staggered honeycomb cell variances.

  \item \emph{Interacting spin response and reflection positivity (Section~\ref{sec:rkky}).}
  For every connected bipartite box, we control the interacting electron-localized spin correlation of half-filled ground states against a positive-cutoff free resolvent bubble \(K^{(d)}\) and integrate along the coupling path to bound ground-state and Gibbs energies against the induced RKKY Hamiltonian \(H_K^{\rkky}\). On \(\Lambda_m^{\cub}\) and on \(\Lambda_L^{\hc}\) with \((L + 3) g \ge 80000\), at weak coupling \(0 < g \le 2^{-22}\) and \(u = 0\) with cutoff \(d = g/20\), the per-site ground-state comparison error vanishes as \(E(g) = g \log^2(20/g) \to 0\) (with an additional thermal term \((T/g^2)\log 8\) at \(T > 0\)). We further prove reflection positivity and Gaussian domination at two distinct levels: first for the cutoff RKKY spin Hamiltonian (yielding multi-output Gaussian measurement and spectral modal bounds), and second directly for the full interacting fermion-spin Hamiltonian via a two-time split-interval transfer family that yields volume-independent mixed infrared bounds at both zero and positive temperatures.

  \item \emph{Zero-temperature RKKY N\'eel order on the honeycomb lattice (Section~\ref{sec:honeycomb}).}
  On the zero-flux honeycomb lattice at \(u = 0\) and every fixed \(0 < g \le 2^{-22}\), combining the interacting mixed infrared bound, real-space square doubling from cell variances to pointwise limits, refined dimer trial bounds, and a certified \(177\)-interval rational mode estimate proves that thermodynamic ground-state spin-correlation limits \(W\) exist and each such limit satisfies \(\lim_{j \to \infty} \eta_i \eta_j W_{ij} = b(W)\) with \(0.0026 \le b(W) \le 1/4\) for every reference site \(i\).

  \item \emph{Finite-temperature RKKY ordering and Curie decay on the \(\pi\)-flux cube (Section~\ref{sec:cubic}).}
  On the \(\pi\)-flux cubic lattice, canonical half-filled and symmetric grand-canonical free energy densities converge to a common bulk limit \(f(g, u, T, h)\) at every \(g, u \ge 0\), \(T > 0\), and staggered field \(h \in \R\), defining a spontaneous staggered magnetization \(m(g, u, T) \in [0, 1/2]\) in the limit \(h \downarrow 0\) taken after the volume limit. At \(u = 0\) and \(0 < g \le 2^{-62}\), we prove \(m(g, 0, T) \ge 0.00012\) uniformly over \(0 < T \le g^2/160\) (with zero-field grand-canonical squared order at least \(0.0004\) on all sufficiently large tori), while a discrete imaginary-time Wick and auxiliary-fermion expansion yields \(m(g, 0, T) = 0\) for all \(T \ge 2^{51} g^2\), confining the upper critical temperature endpoint \(T_c(g, 0) = \sup\{T > 0 : m(g, 0, T) > 0\}\) to \([g^2/160, 2^{51} g^2]\). Turning on centered Hubbard repulsion \(0 \le u \le 2^{-75}\) and \(0 < g \le 2^{-72}\) with \(8 u \le g\) preserves the entire low-temperature ordering window while centered half-filled density cancellations yield \(m(g, u, T) = 0\) for \(T \ge 2^{59} g^2\), giving \(T_c(g, u) \in [g^2/160, 2^{59} g^2]\). Throughout both high-temperature weak-coupling regimes, arbitrary bounded real profiles \(\abs{f_i} \le 1\) satisfy a field-perturbed sitewise grand-canonical Curie response bound \(\abs{\omega_{H - b M(f),\, T}^{\gr}(S_i^z)} \le 256 b/T\) for \(0 < b \le 2^{23} g T\), together with a zero-field grand-canonical variance bound \(1024 N\), an \(O(N \log N)\) zero-field variance bound in both ensembles on sufficiently large boxes, and vanishing normalized squared fluctuations.
\end{enumerate}

The rest of the paper is organized as follows. Section~\ref{sec:model} sets up the finite-volume occupation space, symmetries, periodic lattice families, and finite-volume uniqueness and sign theorems. Section~\ref{sec:strong} develops the strong-coupling singlet gap, chemical-potential plateau, and correlation decay. Section~\ref{sec:rkky} derives the interacting spin-response bounds, RKKY energy comparisons, reflection positivity, and two-time transfer inequalities. Section~\ref{sec:honeycomb} establishes zero-temperature RKKY N\'eel order on the honeycomb lattice, and Section~\ref{sec:cubic} establishes the finite-temperature ordering window, repulsive stability, Wick upper bounds, and sitewise Curie decay on the \(\pi\)-flux cubic lattice. Section~\ref{sec:discussion} discusses physical implications, experimental connections, and open problems. Every mathematical theorem stated in this paper has been formally proved in Lean~4.36.0~\cite{Lean4,Mathlib} in the public repository \url{https://github.com/takkyu2/kondo-qpt-lean} (archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25667881}{doi:10.5281/zenodo.25667881}); Appendix~\ref{app:verification} collects the complete theorem-by-theorem concordance and verification record.

\section{Microscopic Model and Finite-Volume Structure}\label{sec:model}

\subsection{Occupation space and symmetries}\label{subsec:hamiltonian}

Let \(V\) be a finite set of lattice sites with cardinality \(N = \abs{V}\). Each site \(i \in V\) hosts one spin-\(1/2\) itinerant electron orbital and one localized spin-\(1/2\) moment, spanning an \(8\)-dimensional real local space with ordered orthonormal basis
\begin{equation}\label{eq:local-basis}
  \lvert \uparrow\Downarrow\rangle,\;
  \lvert \downarrow\Uparrow\rangle,\;
  \lvert \uparrow\Uparrow\rangle,\;
  \lvert \downarrow\Downarrow\rangle,\;
  \lvert \varnothing\Uparrow\rangle,\;
  \lvert \varnothing\Downarrow\rangle,\;
  \lvert \uparrow\downarrow\Uparrow\rangle,\;
  \lvert \uparrow\downarrow\Downarrow\rangle,
\end{equation}
where single arrows denote electron spin states, double arrows denote localized spin states, and in a doubly occupied site the spin-up electron is created to the left of the spin-down electron. The full finite-volume configuration space is \(\Omega_V = V \to \{0, \dots, 7\}\) of dimension \(8^N\), and observables are real matrices \(A \in \R^{\Omega_V \times \Omega_V}\) acting on real wavefunctions \(v \in \R^{\Omega_V}\).

On a single site, let \(c_\uparrow, c_\downarrow\) denote the real electron annihilation matrices in the basis~\eqref{eq:local-basis}, and let \(S^+\) be the localized spin raising operator, \(S^z = \half(S^+ (S^+)^\mathsf{T} - (S^+)^\mathsf{T} S^+)\), \(s^z = \half(c_\uparrow^\dagger c_\uparrow - c_\downarrow^\dagger c_\downarrow)\), and \(s^+ = c_\uparrow^\dagger c_\downarrow\) (where \(X^\dagger = X^\mathsf{T}\) on real matrices). The local Kondo exchange, singlet projector, centered charge, and electron parity operators are
\begin{equation}\label{eq:local-ops}
  \mathbf{s} \cdot \mathbf{S}
  = s^z S^z + \frac{1}{2}\bigl(s^+ (S^+)^\mathsf{T} + (s^+)^\mathsf{T} S^+\bigr),
  \qquad
  Q = n - 1,
  \qquad
  P = \lvert \mathrm{singlet}\rangle\langle\mathrm{singlet}\rvert,
\end{equation}
where \(\lvert \mathrm{singlet}\rangle = (\lvert \uparrow\Downarrow\rangle - \lvert \downarrow\Uparrow\rangle)/\sqrt{2}\), \(Q\) takes values \(0\) on singly occupied states, \(-1\) on empty states, and \(+1\) on doublons, and the local parity operator \(\pi(b)\) equals \(-1\) on odd electron occupation (basis indices \(0,1,2,3\)) and \(+1\) on even occupation (\(4,5,6,7\)). Writing \(T = \Id - P - Q^2\) for the local triplet projector and \(T^0\) for the \(S_{\mathrm{site}}^z = 0\) triplet projector onto \((\lvert \uparrow\Downarrow\rangle + \lvert \downarrow\Uparrow\rangle)/\sqrt{2}\), elementary matrix algebra verifies the on-site identities
\begin{equation}\label{eq:exchange-split}
  \mathbf{s} \cdot \mathbf{S} = \frac{1}{4}(\Id - Q^2) - P,
  \qquad
  P c_\sigma^\dagger c_\tau P = \frac{1}{2}\delta_{\sigma\tau} P
  \qquad (\sigma, \tau \in \{\uparrow, \downarrow\}).
\end{equation}
Thus the local exchange eigenvalues are \(-3/4\) on the singlet, \(+1/4\) on the triplet, and \(0\) on empty or doubly occupied sites; shifting by \(+3g/4\) yields atomic excitation energies \(0\) (singlet), \(g\) (triplet), and \(3g/4 + u/2\) (holon or doublon).

Given an injective site ordering \(o : V \to \Nat\), the Jordan--Wigner string at site \(i\) is the diagonal matrix \(\Gamma_i(x) = \prod_{j : o(j) < o(i)} \pi(x_j)\), and the lattice fermion operators are \(c_{i\sigma} = \Gamma_i\, (c_\sigma)_i\), where \(A_i\) denotes the single-site operator \(A\) acting on site \(i\) and as the identity elsewhere. For every injective \(o\) and all sites \(i, j \in V\) and spins \(\sigma, \tau \in \{\uparrow, \downarrow\}\), these matrices obey the exact canonical anticommutation relations (CAR) on the full electron-spin Fock space,
\begin{equation}\label{eq:car}
  \{c_{i\sigma}, c_{j\tau}\} = 0,
  \qquad
  \{c_{i\sigma}, c_{j\tau}^\mathsf{T}\} = \delta_{ij}\delta_{\sigma\tau}\,\Id.
\end{equation}
For a real symmetric hopping matrix \(J : V \times V \to \R\), exchange coupling \(g \in \R\), and centered Hubbard repulsion \(u \in \R\), the Hamiltonian~\eqref{eq:intro-H} is
\begin{equation}\label{eq:model-H}
  H(o, J, g, u)
  = -\sum_{i,j \in V} \sum_{\sigma \in \{\uparrow,\downarrow\}}
      J_{ij}\, c_{i\sigma}^\mathsf{T} c_{j\sigma}
    + \sum_{i \in V} \left(
        g\, (\mathbf{s} \cdot \mathbf{S})_i
        + \frac{u}{2}\, Q_i^2
      \right).
\end{equation}
Because \(J\) is symmetric, both orientations \((i,j)\) and \((j,i)\) of an undirected bond appear in the kinetic sum with weight \(-J_{ij}\), so when \(J_{ij} = \pm 1\) on nearest neighbors (with uniform sign \(+1\) on the honeycomb lattice and gauge signs \(\pm 1\) on the \(\pi\)-flux cube), the kinetic term is a standard nearest-neighbor tight-binding hopping of unit magnitude \(t = 1\). There is no direct spin-spin exchange (\(J_H = 0\)).

A \emph{state} on \(V\) is a real linear functional \(\omega : \R^{\Omega_V \times \Omega_V} \to \R\) satisfying \(\omega(\Id) = 1\), \(\omega(A^\mathsf{T}) = \omega(A)\), and \(\omega(A^\mathsf{T} A) \ge 0\) for all real matrices \(A\); every complex density matrix \(\rho\) induces such a functional \(\omega(A) = \re \Tr(\rho A)\) on real observables, and every nonzero real vector \(v\) defines the pure state \(\omega_v(A) = (v^\mathsf{T} A v)/(v^\mathsf{T} v)\). Total centered charge and total spin operators are \(Q_\tot = \sum_i Q_i\), \(S_\tot^+ = \sum_i (S_i^+ + s_i^+)\), and \(S_\tot^z = \sum_i (S_i^z + s_i^z)\). A state \(\omega\) is \emph{half-filled} if \(\omega(Q_\tot^2) = 0\), and lies in \emph{charge sector} \(q \in \R\) if \(\omega(Q_\tot A) = q\,\omega(A)\) for all \(A\); a state is a \emph{half-filled ground state} of \(A\) if it is half-filled and minimizes \(\rho(A)\) over all half-filled states \(\rho\). For any real profile \(f : V \to \R\), we define the weighted localized spin operator
\begin{equation}\label{eq:Mf-def}
  M(f) = \sum_{i \in V} f_i\, S_i^z,
  \qquad
  W_{ij}(\omega) = \omega(S_i^z S_j^z),
  \qquad
  Z_{ij}(\omega) = \omega(s_i^z S_j^z).
\end{equation}
For nonempty \(V\) (\(N > 0\)), we write \(p(\omega) = N^{-1}\sum_i \omega(P_i)\), \(q(\omega) = N^{-1}\sum_i \omega(Q_i^2)\), and \(\tau(\omega) = N^{-1}\sum_i \omega(T_i)\) for the site-averaged singlet, charge-fluctuation, and triplet densities.

\begin{proposition}[Ground-state symmetries and double commutator]\label{prop:symmetries}
Let \(V\) be finite, \(o : V \to \Nat\) injective, \(J\) real symmetric, and \(g, u \in \R\).
\begin{enumerate}
  \item Every real Hamiltonian \(A \in \R^{\Omega_V \times \Omega_V}\) admits at least one half-filled ground state \(\omega\).
  \item A state \(\omega\) is half-filled if and only if it belongs to charge sector \(q = 0\).
  \item The Hamiltonian commutes with total charge and total spin, \([Q_\tot, H] = 0\) and \([S_\tot^+, H] = 0\), where \([S_\tot^+, (S_\tot^+)^\mathsf{T}] = 2 S_\tot^z\).
  \item For every real profile \(f : V \to \R\), the localized-spin double commutator satisfies the exact identity
  \begin{equation}\label{eq:f-sum}
    \bigl[M(f), [H, M(f)]\bigr]
    = \frac{g}{2} \sum_{i \in V} f_i^2\, (P_i - T_i^0).
  \end{equation}
\end{enumerate}
\end{proposition}

\noindent
In particular, since \(P_i - T_i^0 = -2(s_i^x S_i^x + s_i^y S_i^y)\) has expectation \(-4\omega(s_i^z S_i^z)\) in any spin-rotationally invariant state, the double commutator~\eqref{eq:f-sum} directly links spin dynamics to the on-site mixed spin correlation \(\omega(s_i^z S_i^z)\).

We say that a real Hamiltonian \(A\) is a \emph{gapped singlet insulator} with neutral gap parameter \(d > 0\) and repulsion parameter \(u\) if there exist \(e \in \R\) and a unit vector \(v \in \R^{\Omega_V}\) such that:
(i)~\(A v = e v\), \(Q_\tot v = 0\), and \(S_\tot^+ v = (S_\tot^+)^\mathsf{T} v = S_\tot^z v = 0\);
(ii)~\(\omega_v\) is the unique half-filled ground state of \(A\);
(iii)~every state \(\rho\) obeys \(\rho(A) \ge e + \frac{3d}{4}\bigl(1 - \rho(v v^\mathsf{T})\bigr)\);
(iv)~every half-filled state \(\rho\) obeys \(\rho(A) \ge e + d\bigl(1 - \rho(v v^\mathsf{T})\bigr)\); and
(v)~every state \(\rho\) in charge sector \(q \ne 0\) obeys \(\rho(A) \ge e + \bigl(\frac{3d}{4} + \frac{u}{2}\bigr)\abs{q}\).
Note that all gap inequalities hold simultaneously for mixed states as well as pure states.

\subsection{Periodic lattice families}\label{subsec:lattices}

A real symmetric hopping matrix \(J\) is \emph{bipartite} with respect to a sign function \(\eta : V \to \{\pm 1\}\) if \(\eta_i^2 = 1\) for all \(i\) and \(J_{ij} \ne 0\) implies \(\eta_i = -\eta_j\). Our lattice-specific theorems apply to two bipartite periodic families, both equipped with a fixed injective site ordering \(o\) (changing the injective ordering conjugates \(H\) by a diagonal sign matrix and leaves energies and correlations of observables that are even in local electron parity unchanged):
\begin{itemize}
  \item \textbf{Zero-flux honeycomb tori} \(\Lambda_L^{\hc} = \{A, B\} \times (\Z/(L+3)\Z)^2\) (\(L \in \Nat\)), with \(N = 2(L+3)^2 \ge 18\) sites, coordination \(Z = 3\), squared row norm \(z = 3\), uniform nearest-neighbor hopping \(J_{ij}^{\hc} = 1\) across the three bonds \((A, x, y) \leftrightarrow (B, x, y), (B, x-1, y), (B, x, y-1)\), and sublattice sign \(\eta^{\hc}(A, x, y) = +1\), \(\eta^{\hc}(B, x, y) = -1\).
  \item \textbf{\(\pi\)-flux cubic tori} \(\Lambda_m^{\cub} = (\Z/(4m+6)\Z)^3\) (\(m \in \Nat\)), with \(N = (4m+6)^3 \ge 216\) sites, coordination \(Z = 6\), squared row norm \(z = 6\), bipartite sign \(\eta^{\cub}(x) = \prod_{a=1}^3 (-1)^{x_a}\), and signed nearest-neighbor hopping \(J^{\cub}\) carrying Landau gauge signs
  \begin{equation}\label{eq:cube-gauge}
    J_{x,\, x \pm e_a}^{\cub} = \prod_{b < a} (-1)^{x_b}
    \qquad (a \in \{1, 2, 3\}).
  \end{equation}
\end{itemize}
Because the side length \(4m+6\) is even, the gauge~\eqref{eq:cube-gauge} is globally periodic and bipartite, and for every site \(x \in \Lambda_m^{\cub}\) and every pair of distinct oriented steps \(a, b\) along different axes, the oriented plaquette product satisfies
\begin{equation}\label{eq:plaquette}
  J_{x,\, x+a}^{\cub}\, J_{x+a,\, x+a+b}^{\cub}\, J_{x+a+b,\, x+b}^{\cub}\, J_{x+b,\, x}^{\cub} = -1,
\end{equation}
so every elementary square face (including those crossing the periodic boundary seams) encloses magnetic flux \(\pi\). Because the period \(4m+6 \equiv 2 \pmod{4}\) shifts the folded Bloch momenta away from the nodal points, the \(\pi\)-flux hopping matrix \(J^{\cub}\) is strictly invertible on every torus \(\Lambda_m^{\cub}\) (Section~\ref{subsec:bubble}).

\subsection{Finite-volume uniqueness and strict spin signs}\label{subsec:finite-law}

Before specializing to strong or weak coupling, we record the exact finite-volume structure that holds across the entire quadrant \(g > 0\), \(u \ge 0\). Building on particle-hole spin-reflection positivity for half-filled Hubbard, Kondo--Hubbard, and Kondo lattice models~\cite{Lieb1989,Yanagisawa1995,Shen1996,Tsunetsugu1997,Miyao2021}, adapted directly to the real occupation basis with explicit Jordan--Wigner reordering signs, a real ground-state matrix \(X\) (without assuming symmetry of \(X\)) is embedded into the symmetric block matrix \(\bigl(\begin{smallmatrix}0 & X \\ X^\mathsf{T} & 0\end{smallmatrix}\bigr)\) and decomposed as \(P - N\) with \(P, N \succeq 0\); positive semidefiniteness of the split parts \(P\) and \(N\) together with irreducibility of hopping and local exchange then forces global ground-state simplicity across all charge sectors and strict staggered signs in all three spin-correlation channels (strengthening earlier half-filled sector and transverse-sign results~\cite{Shen1996,Tsunetsugu1997,Miyao2021}).

\begin{theorem}[Finite-volume uniqueness and strict correlations]\label{thm:bipartite-finite}
Let \(V\) be a finite nonempty set with injective ordering \(o\), connected real symmetric bipartite hopping \(J\) with sublattice signs \(\eta\), \(g > 0\), and \(u \ge 0\). Then:
\begin{enumerate}
  \item There exists \(d > 0\) (possibly depending on the box) such that \(H(o, J, g, u)\) is a gapped singlet insulator with neutral gap \(d\) and repulsion parameter \(0\).
  \item Every half-filled ground state \(\omega\) of \(H(o, J, g, u)\) is the unique global minimizer over all states (across all charge sectors).
  \item For every pair of sites \(i, j \in V\), the localized, mixed, and itinerant \(z\)-spin correlations satisfy strict staggered signs:
  \begin{equation}\label{eq:strict-signs}
    \eta_i \eta_j\, \omega(S_i^z S_j^z) > 0,
    \qquad
    \eta_i \eta_j\, \omega(s_i^z S_j^z) < 0,
    \qquad
    \eta_i \eta_j\, \omega(s_i^z s_j^z) > 0.
  \end{equation}
\end{enumerate}
In particular, all three conclusions hold on every honeycomb torus \(\Lambda_L^{\hc}\) and every \(\pi\)-flux cubic torus \(\Lambda_m^{\cub}\) for all \(g > 0\) and \(u \ge 0\).
\end{theorem}

To formulate infinite-volume spin correlations cleanly, let \(\Lambda_\infty^{\hc} = \{A, B\} \times \Z^2\) and \(\Lambda_\infty^{\cub} = \Z^3\), with canonical modular projections \(\pi_L^{\hc} : \Lambda_\infty^{\hc} \to \Lambda_L^{\hc}\) and \(\pi_m^{\cub} : \Lambda_\infty^{\cub} \to \Lambda_m^{\cub}\). A kernel \(W : \Lambda_\infty \times \Lambda_\infty \to \R\) is a \emph{thermodynamic spin-correlation limit} at fixed \((g, u)\) if there exist finite-volume half-filled ground states \(\omega_n\) and a strictly increasing sequence of box sizes \(\varphi(n)\) such that \(\omega_{\varphi(n)}(S_{\pi_{\varphi(n)}(i)}^z S_{\pi_{\varphi(n)}(j)}^z) \to W_{ij}\) for every fixed pair \(i, j \in \Lambda_\infty\). Notice that the volume limit is always taken at fixed \((g, u)\) \emph{before} sending the spatial separation \(\abs{i - j} \to \infty\).

\begin{proposition}[Existence and structure of bulk limits]\label{prop:bulk-limits}
Fix any \(g > 0\) and \(u \ge 0\). On both \(\Lambda_\infty^{\hc}\) and \(\Lambda_\infty^{\cub}\), thermodynamic spin-correlation limits \(W\) exist, and every such limit is symmetric, translation invariant, positive semidefinite on all finite real tests (with repetitions allowed), satisfies \(W_{ii} = 1/4\), \(\abs{W_{ij}} \le 1/4\), and obeys the weak staggered sign \(\eta_i \eta_j W_{ij} \ge 0\) for all \(i, j\). Moreover, on the honeycomb lattice, defining the staggered cell correlation
\begin{equation}\label{eq:honey-cell}
  C_W(x) = \frac{1}{4}\sum_{\alpha, \beta \in \{A, B\}} \eta(\alpha)\eta(\beta)\, W_{(\alpha, x),\, (\beta, 0)}
  \qquad (x \in \Z^2)
\end{equation}
and the \(R \times R\) block average \(V_R(W) = R^{-4}\sum_{y, z \in \{0, \dots, R-1\}^2} C_W(y - z)\), there exists \(b \in [0, 1/4]\) such that \(V_R(W) \ge b\) for all \(R \ge 1\) and \(\lim_{R \to \infty} V_R(W) = b\).
\end{proposition}

\section{Strong-Coupling Kondo Singlet Insulator}\label{sec:strong}

At strong Kondo exchange \(g \gg 1\), the atomic ground state of~\eqref{eq:model-H} is the product of on-site Kondo singlets with energy \(-3g/4\) per site, separated by a gap \(g\) to local triplets and \(3g/4 + u/2\) to empty or doubly occupied sites~\cite{Zheng2003}. In this section we establish nonperturbative excitation budgets, volume-independent neutral and charge gaps down to \(g = 3 Z\), a grand-canonical incompressibility plateau, and vanishing spin correlations at infinity for all \(u \ge 0\).

\subsection{Nonperturbative excitation budgets}\label{subsec:budgets}

Resolving the hopping star incident to each site using the canonical anticommutation relations~\eqref{eq:car} and balancing the kinetic energy against the local charge and triplet excitation costs simultaneously yields a volume-uniform ground-state budget whose threshold depends only on the squared row norm \(z\) of the hopping matrix.

\begin{theorem}[Strong-coupling excitation budget]\label{thm:strong-budget}
Let \(V\) be finite and nonempty, \(o\) injective, \(J\) real symmetric with \(J_{ii} = 0\) and \(\sum_j J_{ij}^2 \le z\) for all \(i \in V\), and \(g > 0\) with \(g^2 \ge 27 z\).
\begin{enumerate}
  \item For every \(u \in \R\) and every half-filled ground state \(\omega\) of \(H(o, J, g, u)\),
  \begin{equation}\label{eq:ground-budget}
    13 g^2\bigl(q(\omega) + \tau(\omega)\bigr)
    + \frac{39}{2}\, g u\, q(\omega)
    \le 27 z\, p(\omega).
  \end{equation}
  \item For every \(u \ge 0\) and every half-filled ground state \(\omega\) of \(H(o, J, g, u)\), the mean singlet density obeys
  \begin{equation}\label{eq:singlet-weight}
    p(\omega) \ge \frac{13 g^2}{13 g^2 + 27 z}.
  \end{equation}
  \item On every honeycomb torus \(\Lambda_L^{\hc}\) (\(z = 3\)) for \(g \ge 9\), \(u \ge 0\), and every half-filled ground state \(\omega\),
  \[
    p(\omega) \ge \frac{13}{14},
    \qquad
    q(\omega) + \tau(\omega) + \frac{u}{g}\, q(\omega) \le \frac{1}{14},
    \qquad
    -\frac{27}{13 g} \le \frac{\omega(H)}{N} + \frac{3g}{4} \le 0.
  \]
  On every \(\pi\)-flux cubic torus \(\Lambda_m^{\cub}\) (\(z = 6\)) for \(g \ge 18\), \(u \ge 0\), and every half-filled ground state \(\omega\),
  \[
    p(\omega) \ge \frac{26}{27},
    \qquad
    q(\omega) + \tau(\omega) + \frac{u}{g}\, q(\omega) \le \frac{1}{27},
    \qquad
    -\frac{54}{13 g} \le \frac{\omega(H)}{N} + \frac{3g}{4} \le 0.
  \]
\end{enumerate}
\end{theorem}

\noindent
Notice that no translation invariance of \(\omega\) is assumed in~\eqref{eq:ground-budget}--\eqref{eq:singlet-weight}, and the ground-state energy density above the atomic singlet minimum \(-3g/4\) is bounded inside \([-9z/(13g), 0]\), consistent with the \(O(z/g)\) virtual hopping scale.

\subsection{Volume-independent neutral and charge gaps}\label{subsec:uniform-gaps}

An elementary finite-volume estimate first yields a unique gapped singlet insulator for any finite nonempty \(V\), injective \(o\), zero-diagonal real symmetric \(J\) with \(\sum_j J_{ij}^2 \le z\), \(g > 0\), \(u \ge 0\), and \(16(N + 2) z < 9 g^2\), with neutral-gap lower bound
\begin{equation}\label{eq:finite-gap}
  d_{\mathrm{fin}} = \frac{g}{2} - \frac{4}{3}\, \frac{z (g/2)}{3 (g/2)^2 - 4 z}\, (N - 1),
\end{equation}
together with \(\omega(M(f)) = 0\) and \(4 d_{\mathrm{fin}}\, \omega(M(f)^2) \le g \sum_i f_i^2\) for every half-filled ground state \(\omega\) and every real profile \(f\). Because the required coupling grows as \(\sqrt{N}\), eliminating the volume dependence requires a local similarity transformation in the spirit of Kirkwood--Thomas and local cluster expansions~\cite{Kirkwood1983,Yarotsky2006,Bravyi2008}.

We dress the atomic singlet vacuum \(\lvert \Omega_0 \rangle\) by the exponential of a sum of commuting even-parity excited-cluster creation operators organized by excited sites and their local multiplet labels (singlet, triplet, and charged doublets). As in the local Kirkwood--Thomas expansion of Bravyi, DiVincenzo, and Loss~\cite{Bravyi2008}, because a hopping bond touches only its two endpoints, the similarity-transformed bond operator is an exact polynomial of degree four in the creation amplitudes incident to those two sites. Its first difference therefore satisfies an exact three-point Simpson commutator identity using only endpoint and midpoint commutators. Rooting the amplitudes at a site converts the global ground-state equation into a local contraction on a compact invariant set: any minimizer of the defect norm must have vanishing defect (and therefore solves the fixed-point equation), and the same column bound that enforces contraction yields the lower bound on the transformed Hamiltonian above the vacuum.

For general bounded-degree hopping matrices, this construction yields a volume-independent insulator for \(g \ge 155 Z\). On the periodic honeycomb and \(\pi\)-flux cubic lattices, centering the invariant set at the first iterate and exploiting the signed spatial symmetries (including the \(\pi\)-flux gauge and Jordan--Wigner parity signs) together with the overlap of singlet projectors sharing a vertex tightens the residual column bound to \((59 Z / 20)\) times the local energy weight, lowering the coupling threshold all the way to \(g = 3 Z\).

\begin{theorem}[Volume-independent Kondo singlet insulator]\label{thm:uniform-gaps}
Let \(V\) be finite, \(o\) injective, \(J\) real symmetric, \(g > 0\), and \(u \ge 0\).
\begin{enumerate}
  \item \emph{General bounded-degree graphs.} If \(\sum_j \abs{J_{ij}} \le Z\) for all \(i \in V\) (\(Z \ge 0\)) and \(g \ge 155 Z\), then with \(d = g - 45 Z > 0\), the Hamiltonian \(H(o, J, g, u)\) is a gapped singlet insulator with neutral gap \(d\) and repulsion parameter \(u\), and every half-filled ground state \(\omega\) satisfies
  \begin{equation}\label{eq:mag-variance}
    \omega(M(f)) = 0,
    \qquad
    4 d\, \omega\bigl(M(f)^2\bigr) \le g \sum_{i \in V} f_i^2
    \qquad (\forall f : V \to \R).
  \end{equation}
  \item \emph{Zero-flux honeycomb tori.} For every \(L \in \Nat\), \(g \ge 9\), and \(u \ge 0\), \(H(o, J^{\hc}, g, u)\) on \(\Lambda_L^{\hc}\) is a gapped singlet insulator with neutral gap \(d = g - 177/20 \ge 3/20\) and repulsion parameter \(u\).
  \item \emph{Three-dimensional \(\pi\)-flux cubic tori.} For every \(m \in \Nat\), \(g \ge 18\), and \(u \ge 0\), \(H(o, J^{\cub}, g, u)\) on \(\Lambda_m^{\cub}\) is a gapped singlet insulator with neutral gap \(d = g - 177/10 \ge 3/10\) and repulsion parameter \(u\).
\end{enumerate}
\end{theorem}

\noindent
For example, at the threshold \(g = 9, u = 0\) on the honeycomb lattice, the neutral gap is at least \(3/20\), the single-electron addition or removal cost is at least \(3d/4 = 9/80\), and the conventional charge gap (sum of addition and removal energies; compare Tian's general inequality relating the charge gap to the spin-excitation gap~\cite{Tian1998}) is at least \(9/40\). Turning on \(u > 0\) raises the certified charge-gap lower bound linearly by \(u/2\) per added or removed electron without degrading the coupling threshold or the neutral-gap lower bound.

\subsection{Incompressibility plateau and correlation decay}\label{subsec:plateau-decay}

Combining the gapped singlet property of Theorem~\ref{thm:uniform-gaps} with total charge conservation, signed lattice symmetries, and the localized-spin double commutator~\eqref{eq:f-sum} produces three immediate physical consequences: an exact grand-canonical incompressibility plateau, sitewise singlet bounds, and vanishing spin correlations in the thermodynamic limit.

\begin{theorem}[Charge plateau and correlation decay]\label{thm:plateau-decay}
Let \(u \ge 0\).
\begin{enumerate}
  \item \emph{Nonempty charge sectors and chemical-potential plateau.} For every finite \(V\) and every integer \(0 \le k \le \abs{V}\), both charge sectors \(q = +k\) and \(q = -k\) are nonempty. Whenever \(H(o, J, g, u)\) is a gapped singlet insulator with neutral gap \(d > 0\) and repulsion parameter \(u\), its half-filled ground state \(\omega\) satisfies, for every state \(\rho\) (without assuming definite charge) and every \(\abs{\mu} < 3d/4 + u/2\),
  \begin{equation}\label{eq:charge-plateau}
    \omega(H) + \left(\frac{3d}{4} + \frac{u}{2}\right)\abs{\rho(Q_\tot)} \le \rho(H),
    \qquad
    \rho(H - \mu Q_\tot) \le \omega(H - \mu Q_\tot) \iff \rho = \omega.
  \end{equation}
  \item \emph{Sitewise singlet weights and magnetic variance.} On every honeycomb torus \(\Lambda_L^{\hc}\) for \(g \ge 9\), the unique half-filled ground state \(\omega\) obeys \(\omega(P_i) \ge 13/14\) at every site \(i\) and~\eqref{eq:mag-variance} with \(d = g - 177/20\). On every \(\pi\)-flux cubic torus \(\Lambda_m^{\cub}\) for \(g \ge 18\), it obeys \(\omega(P_i) \ge 26/27\) at every site \(i\) and~\eqref{eq:mag-variance} with \(d = g - 177/10\).
  \item \emph{Thermodynamic correlation decay.} For \(g \ge 9\) on \(\Lambda_\infty^{\hc}\) (with \(d = g - 177/20\)) and for \(g \ge 18\) on \(\Lambda_\infty^{\cub}\) (with \(d = g - 177/10\)), thermodynamic spin-correlation limits \(W\) exist and every such limit satisfies
  \begin{equation}\label{eq:l2-decay}
    \sum_{j \in \Lambda_\infty} W_{ij}^2 \le \frac{g}{16 d}
    \qquad (\forall i \in \Lambda_\infty),
    \qquad
    \lim_{j \to \infty} W_{ij} = 0.
  \end{equation}
  Moreover, on the honeycomb lattice for \(g \ge 9\), every bulk limit \(W\) obeys the explicit block-variance decay
  \begin{equation}\label{eq:block-decay}
    0 \le V_R(W) \le \frac{g}{8(g - 177/20)\, R^2}
    \qquad (\forall R \ge 1),
    \qquad
    \lim_{R \to \infty} V_R(W) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\noindent
The row-wise \(\ell^2\) bound~\eqref{eq:l2-decay} follows cleanly from~\eqref{eq:mag-variance} together with Cauchy--Schwarz and \(W_{ii} = 1/4\) by taking the magnetic test profile \(f_j\) to be a finite truncation of the correlation row \(W_{ij}\) itself, since \(\omega(M(f)^2) = \sum_{j,k} f_j f_k W_{jk}\). Although this elementary \(\ell^2\) argument does not yield an explicit exponential decay rate (whereas qualitative exponential clustering of local even-parity correlations already follows from the uniform spectral gap \(\Delta \ge 3d/4 > 0\) above the unique singlet ground state by the Hastings--Koma theorem~\cite{Hastings2006}), it directly and completely rules out long-range magnetic order throughout \(g \ge 9\) (honeycomb) and \(g \ge 18\) (\(\pi\)-flux cube) for all \(u \ge 0\).

\section{Interacting Spin Response and RKKY Energy Bounds}\label{sec:rkky}

Proving long-range N\'eel order at weak coupling \(g \ll 1\) requires turning the heuristic perturbative RKKY picture into rigorous finite-volume inequalities that survive the thermodynamic limit at fixed \(g > 0\). In this section we introduce the positive-cutoff free bubble kernel, derive nonperturbative bounds on the interacting electron-localized spin response and coupling-path energy comparison, and establish reflection positivity and Gaussian domination for both the effective spin Hamiltonian and a direct interacting two-time transfer family.

\subsection{Cutoff free bubble kernel}\label{subsec:bubble}

For a real symmetric hopping matrix \(J\) on a finite site set \(V\), the one-body tight-binding Hamiltonian is \(h = -J\), and its imaginary-frequency resolvent at \(s > 0\) is
\begin{equation}\label{eq:free-resolvent}
  R(s) = (\ii s\,\Id + J)^{-1} \in \C^{V \times V}.
\end{equation}
For any frequency cutoff \(d > 0\), define the positive-frequency tail integral \(I_d(i, j) = \int_d^\infty \abs{R_{ij}(s)}^2\, ds\) and the unsigned and signed free bubble kernels
\begin{equation}\label{eq:cutoff-kernel}
\begin{aligned}
  K_{ij}^{(d)} &= \frac{2 I_d(i, j) - I_{2d}(i, j)}{2\pi}, \\
  B_{ij}^{(d)} &= \frac{1}{2\pi}\left(
    2\int_d^\infty \re\bigl(R_{ij}(s) R_{ji}(s)\bigr)\, ds
    - \int_{2d}^\infty \re\bigl(R_{ij}(s) R_{ji}(s)\bigr)\, ds
  \right).
\end{aligned}
\end{equation}
The piecewise-constant frequency weight (\(0\) on \((0, d]\), \(2\) on \((d, 2d]\), and \(1\) on \((2d, \infty)\)) cancels the leading \(O(d/x)\) cutoff discrepancy against the Fermi step function at fixed \(x \ne 0\). We also write \(q_i^2(s) = \sum_{y \in V} \abs{R_{yi}(s)}^2\) for the squared resolvent column norm and \(\norm{K^{(d)}}_i = \sum_{y \in V} K_{yi}^{(d)}\) for the column sum at site \(i\).

\begin{proposition}[Properties of the cutoff free bubble]\label{prop:cutoff-bubble}
Let \(J\) be real symmetric and bipartite with sublattice signs \(\eta\), and let \(d > 0\).
\begin{enumerate}
  \item For every \(s > 0\), \(\ii s\,\Id + J\) is invertible, \(R_{ij}(s) R_{ji}(s) = -\eta_i \eta_j \abs{R_{ij}(s)}^2\), and \(s \mapsto \abs{R_{ij}(s)}^2\) is integrable on \((d, \infty)\).
  \item For all \(i, j \in V\), \(B_{ij}^{(d)} = -\eta_i \eta_j K_{ij}^{(d)}\) with \(K_{ij}^{(d)} \ge 0\), \(K_{ij}^{(d)} > 0\) whenever \(J_{ij} \ne 0\), and \(\norm{K^{(d)}}_j \le (\pi d)^{-1}\).
  \item If \(\sum_k \abs{J_{ik}} \le Z\) for all \(i\), then for every \(1\)-Lipschitz real function \(f\) on the hopping graph with \(f_j = 0\),
  \[
    \sum_{i \in V} f_i^2 K_{ij}^{(d)} \le \frac{Z^2}{3\pi d^3}.
  \]
  \item On every honeycomb torus \(\Lambda_L^{\hc}\), \(B_{x,y}^{(d)} \ge 2/(405\pi)\) for every nearest-neighbor bond \((x, y)\) and \(0 < d \le 3/2\); on every \(\pi\)-flux cubic torus \(\Lambda_m^{\cub}\), \(B_{x,y}^{(d)} \ge 1/(1620\pi)\) for every nearest-neighbor bond and \(0 < d \le 3\).
\end{enumerate}
\end{proposition}

\noindent
In contrast to the formal \(d = 0\) static RKKY susceptibility on bipartite lattices~\cite{Saremi2007}, which encounters zero-mode subtleties on finite graphs hosting Dirac nodes~\cite{Bunder2009}, the positive frequency cutoff \(d > 0\) guarantees exact nonnegativity \(K_{ij}^{(d)} \ge 0\) everywhere and uniform nearest-neighbor positivity on every finite torus. Crucially, both periodic lattice families admit explicit one-body resolvent estimates below the bandwidth:
\begin{itemize}
  \item \emph{\(\pi\)-flux cubic tori.} Because the \(\pi\)-flux gauge cancels all cross-axis terms in \((J^{\cub})^2\), the folded frequencies on side \(4m + 6\) are odd multiples of the half-step and avoid zero modes completely. Shell counting yields the box-independent bounds \(q_x^2(s) \le 4/3\) and \(\norm{K^{(s)}}_x \le 7/6\) for all \(s > 0\), and for every \(0 < s \le 1\) and \(x \in \Lambda_m^{\cub}\),
  \begin{equation}\label{eq:cube-freq}
    \norm{K^{(s)}}_x \le 0.372,
    \qquad
    \frac{1}{\pi}\left(2\int_s^\infty \frac{q_x^2(v)}{v}\, dv - \int_{2s}^\infty \frac{q_x^2(v)}{v}\, dv\right)
    \le \frac{\frac{4}{3}\bigl(\log(1/s) + \frac{7}{10}\bigr) + \frac{1}{2}}{\pi}.
  \end{equation}
  \item \emph{Zero-flux honeycomb tori.} Summing one periodic momentum coordinate analytically by a geometric series and bounding the remaining interval by an inverse hyperbolic sine integral (retaining endpoint terms so that sequences passing directly through the Dirac points are allowed) yields, for all \(0 < s \le 1\) and \((L + 3) s \ge 4000\) with \(\ell = \log(1/s)\),
  \begin{equation}\label{eq:honey-freq}
    q_x^2(s) \le 0.742 + 0.381\,\ell,
    \qquad
    \norm{K^{(s)}}_x \le 0.338,
  \end{equation}
  and tail integral at most \(\bigl(0.742\,\ell + \frac{0.381}{2}\ell^2 + 0.7(0.742 + 0.381\,\ell) + \frac{1}{2}\bigr)/\pi\).
\end{itemize}

\subsection{Exact response bounds and coupling-path energy comparison}\label{subsec:response-rkky}

We next compare the actual interacting mixed spin correlation \(Z_{ij}(\omega) = \omega(s_i^z S_j^z)\) against the linear action of the unsigned free bubble \(K^{(d)}\) with bipartite signs on the localized-spin correlations \(W_{yj}(\omega)\). Write the Fermi function \(f_T(x) = (1 + e^{x/T})^{-1}\) for \(T > 0\) (and \(f_0(x) = \mathbf{1}_{x < 0} + \half \mathbf{1}_{x = 0}\) at \(T = 0\)) and the smooth-tail resolvent approximation
\[
  \widetilde{f}_d(x) = \frac{1}{2} + \frac{1}{\pi}\left(2\int_d^\infty \re\frac{1}{\ii s - x}\, ds - \int_{2d}^\infty \re\frac{1}{\ii s - x}\, ds\right).
\]
For every \(d > 0\), \(0 \le T \le d/2\), and \(x \in \R\) (including \(x = 0\)), the sharp cutoff bound
\begin{equation}\label{eq:sharp-cut}
  \abs{f_T(x) - \widetilde{f}_d(x)} \le \frac{d^2}{2(d^2 + x^2)}
\end{equation}
holds uniformly. Combined with three exact local Gram identities in the \(8\)-state space (the anticommutator identities \(\{A^\mathsf{T}, A\}\) for \(A = [c_\sigma, \mathbf{s}\cdot\mathbf{S}]\) and \(A = [S^z c_\sigma, \mathbf{s}\cdot\mathbf{S}]\), together with the product identity \(\tau^\mathsf{T}\tau\) for the spin torque \(\tau = [S^z, \mathbf{s}\cdot\mathbf{S}]\)) and the exact linear short-time two-leg identity
\begin{equation}\label{eq:short-time}
  \sum_{\sigma \in \{\uparrow,\downarrow\}} \frac{\sigma}{16}\Bigl(
    \bigl\{[H, c_{i\sigma}^\mathsf{T}], c_{i\sigma}\bigr\}
    - \bigl\{[H, c_{i\sigma}], c_{i\sigma}^\mathsf{T}\bigr\}
  \Bigr)
  = \frac{g}{8}\, S_i^z - \frac{u}{4}\, s_i^z
\end{equation}
(where \(\sigma = +1\) for \(\uparrow\) and \(-1\) for \(\downarrow\)), the Heisenberg equation of motion yields an interacting response bound for every injective \(o\), connected real symmetric bipartite \(J\), \(g > 0\), \(u \ge 0\), \(d > 0\), and every \emph{half-filled ground state} \(\omega\) of \(H(o, J, g, u)\):
\begin{equation}\label{eq:response-ground}
  \left\lvert
    Z_{ij}(\omega)
    + \sum_{y \in V} \eta_i \eta_y K_{yi}^{(d)}\bigl(g W_{yj}(\omega) - 2 u Z_{yj}(\omega)\bigr)
  \right\rvert
  \le \mathcal{R}_i(d, m, k) + \mathcal{P}_j(\omega)\, \norm{K^{(d)}}_i,
\end{equation}
with \(m = 3g/4 + u/2\) and \(k = g + u/4\), where
\[
  \mathcal{R}_i(d, m, k)
  = \frac{(d + m)(d/2 + k)}{2}\, q_i^2(d)
    + \frac{k m}{\pi}\left(2\int_d^\infty \frac{q_i^2(s)}{s}\, ds - \int_{2d}^\infty \frac{q_i^2(s)}{s}\, ds\right),
\]
and \(\mathcal{P}_j(\omega) = \norm{p_{j,\uparrow}}_2 + \norm{p_{j,\downarrow}}_2\) is the sum of the \(\ell^2\) norms of the two spin-channel commutator correction columns \(p_{j,\sigma}(x) = \frac{g}{2}\,\omega\bigl(c_{x\sigma}^\mathsf{T} [S_j^z, S_j^{\sigma}] c_{j,-\sigma}\bigr)\) (with \(S_j^{\uparrow} = S_j^+\) and \(S_j^{\downarrow} = S_j^-\)). Choosing an orthonormal real eigenbasis \((U, e)\) of \(h = -J\) and integrating damped one-body flows over \([0, b]\) (\(b \ge 0\)) removes the state dependence of \(\mathcal{P}_j(\omega)\) for every half-filled ground state \(\omega\), controlling simultaneously \(\abs{Z_{ij}(\omega)}\), the local charge-fluctuation density \(\abs{\omega(Q_i^2) - 1/2}\) (where \(Q_i^2 = 1 - n_i + 2 n_{i\uparrow} n_{i\downarrow}\), so \(\abs{\omega(Q_i^2) - 1/2} = 2\abs{\omega(n_{i\uparrow} n_{i\downarrow}) - 1/4}\) at local half filling), the local exchange energy \(\omega(\mathbf{s}_i\cdot\mathbf{S}_i) = 3 Z_{ii}(\omega)\), and the mixed-correlation error against the free bubble (with improved force constants \(7g/16 + u/2\) and \(519g/1000 + u/4\) whenever the one-body damped loss is at most \(10^{-4}\) at every site). Analogous bounds hold in the symmetric grand-canonical ensemble for \(0 \le T \le d/2\) (and \(2 b T \le 1\) for the damped-flow bound).

To compare total energies against the effective localized-spin interaction, define for any kernel \(K : V \times V \to \R\) and bipartite signs \(\eta\) the RKKY spin Hamiltonian (retaining the diagonal term \(i = j\), which contributes a constant)
\begin{equation}\label{eq:rkky-def}
  H_K^{\rkky} = -\frac{1}{2} \sum_{i,j \in V} \eta_i \eta_j K_{ji}\, \mathbf{S}_i \cdot \mathbf{S}_j,
\end{equation}
together with the off-site kernel mass \(M_{\mathrm{off}}(K) = \sum_{i \ne j} K_{ji}\) and off-site staggered moment \(O_{\mathrm{off}}(K, \eta, \omega) = \sum_{i \ne j} K_{ji} \eta_i \eta_j W_{ij}(\omega)\). Write \(E_{\min}(A) = \inf\{\omega(A) : \omega\text{ is a state}\}\) for the unrestricted ground-state energy of \(A\), and for temperature \(T > 0\) define both the canonical half-filled Gibbs state \(\omega_{A,T}^{\can}\) (projected onto \(Q_\tot = 0\) with partition function \(Z^{\can}(A, T)\)) and the symmetric grand-canonical Gibbs state \(\omega_{A,T}^{\gr}\) (full occupation trace with partition function \(Z^{\gr}(A, T)\)). Whenever \(o\) is injective, \(J\) is real symmetric, connected, and bipartite, \(g > 0\), \(u \ge 0\), and \(T > 0\), Theorem~\ref{thm:bipartite-finite} identifies the half-filled ground state with the unrestricted minimum \(E_{\min}(H)\), so \(Z^{\can}, Z^{\gr} > 0\) and both Gibbs states obey the internal-energy bound
\begin{equation}\label{eq:gibbs-energy}
  \omega_{H, T}^{\can/\gr}(H) \le E_{\min}(H) + N T \log 8.
\end{equation}
Tracking \(E_{\min}\bigl(H(o, J, s, u) + (r - s^2) H_K^{\rkky}\bigr)\) along \(s \in [0, g]\) via smooth upper-envelope frozen-state trial energies at each parameter (without assuming differentiability of the minimum at level crossings) yields a general finite-volume comparison theorem, which specializes at weak coupling using~\eqref{eq:cube-freq}--\eqref{eq:honey-freq} to the quantitative estimate below. Let
\begin{equation}\label{eq:error-scale}
  E(g) = g \log^2\!\left(\frac{20}{g}\right),
  \qquad
  \lim_{g \downarrow 0} E(g) = 0,
\end{equation}
and set \(K = K^{(g/20)}\). Also define for \(a \ge 0\) the split-interval imaginary-time slab insertion at site \(i\): writing \(\alpha_x(X) = e^{x H} X e^{-x H}\) and the half-interval average \(\bar{X}_a = \int_0^1 \alpha_{at/2}(X)\, dt\),
\begin{equation}\label{eq:slab-def}
  \mathcal{S}_a(i)
  = \frac{1}{4}\sum_{\sigma \in \{\uparrow, \downarrow\}} \sigma\,
    \Bigl(
      \bigl(\overline{c_{i\sigma}}_{-a}\bigr)^\mathsf{T} \overline{c_{i\sigma}}_{-a}
      - \overline{c_{i\sigma}}_a \bigl(\overline{c_{i\sigma}}_a\bigr)^\mathsf{T}
    \Bigr).
\end{equation}
For injective \(o\), zero-diagonal real symmetric \(J\) with \(\sum_j \abs{J_{ij}} \le Z\) (\(Z \ge 0\)), \(g > 0\), \(u \ge 0\), \(2 Z + 3g/4 + u/2 \le r\), and \(0 < 4 a r \le 1\), the short-time expansion~\eqref{eq:short-time} shows that the finite difference
\(\widetilde{S}_a(i) = \frac{8}{a g}\bigl(\mathcal{S}_{2a}(i) - \mathcal{S}_a(i) + \frac{a u}{4}\mathcal{S}_a(i)\bigr)\)
recovers \(S_i^z\) in operator norm up to \(a(80 r^2 + 4 u r)/g\), while \(\mathcal{S}_a(i) - s_i^z\) has operator norm at most \(a r / (1 - a r)\). Furthermore, on both periodic lattices at \(u = 0\), \(0 < g \le 1\), and \(0 < a \le 1/512\), \(g\)-uniform short-time bounds control the mixed correlation \(\abs{Z_{ij}(\omega)} \le C g\), the Dirichlet form \(\mathcal{D}_H(\omega, M(f)) = \half\,\omega([M(f), [H, M(f)]]) \le C g^2 \sum_i f_i^2\), and the recovered spin-correlation error \(\abs{\omega(\widetilde{S}_a(i) S_j^z) - W_{ij}(\omega)} \le R a\) (with \((C, R) = (1260, 605250)\) on \(\Lambda_L^{\hc}\) for \((L+3)g \ge 1\), and \((49/6, 4370)\) on every \(\Lambda_m^{\cub}\), in both half-filled ground states and grand Gibbs states with \(0 < T \le g/2\)). At sharper weak coupling \(0 < g \le 2^{-22}\), the bounds tighten dramatically:

\begin{theorem}[Quantitative weak-coupling RKKY and response control]\label{thm:weak-rkky}
Let \(u = 0\), \(0 < g \le 2^{-22}\), and \(K = K^{(g/20)}\). Consider either a honeycomb torus \(\Lambda_L^{\hc}\) with \((L + 3) g \ge 80000\) (with constants \(C_1 = 0.085\), \(C_2 = 5.83\)) or any \(\pi\)-flux cubic torus \(\Lambda_m^{\cub}\) (with constants \(C_1 = 0.094\), \(C_2 = 11.6\)), and write \(N = \abs{V}\).
\begin{enumerate}
  \item \emph{Coupling-path energy comparison.} For every \(r \in [0, g^2]\),
  \begin{equation}\label{eq:rkky-shift}
    \begin{aligned}
      &\Bigl\lvert
        E_{\min}\bigl(H(g, 0) + (r - g^2) H_K^{\rkky}\bigr)
        - \bigl(E_{\min}(H(0, 0)) + r E_{\min}(H_K^{\rkky})\bigr)
      \Bigr\rvert \\
      &\qquad \le 0.02664\, N g^2 E(g).
    \end{aligned}
  \end{equation}
  \item \emph{RKKY energy excess and weighted moment.} Every half-filled ground state \(\omega\) of \(H(g, 0)\) obeys
  \begin{align}
    \omega(H_K^{\rkky}) - E_{\min}(H_K^{\rkky}) &\le 0.05328\, N E(g), \label{eq:rkky-excess} \\
    \frac{M_{\mathrm{off}}(K)}{12} - O_{\mathrm{off}}(K, \eta, \omega) &\le 0.03552\, N E(g), \label{eq:rkky-moment}
  \end{align}
  and for every \(T > 0\) in either the canonical or grand-canonical ensemble,
  \begin{equation}\label{eq:rkky-thermal}
    \omega_{H(g,0), T}^{\can/\gr}(H_K^{\rkky}) - E_{\min}(H_K^{\rkky})
    \le N\left(0.05328\, E(g) + \frac{T}{g^2}\log 8\right).
  \end{equation}
  \item \emph{Pointwise mixed response and quadratic slab fit.} For every half-filled ground state \(\omega\) and every grand-canonical Gibbs state \(\omega_{H(g,0), T}^{\gr}\) with \(0 < T \le g/40\), all sites \(i, j\), all real profiles \(f\), and all \(0 \le a \le 1/256\),
  \begin{align}
    \left\lvert Z_{ij}(\omega) + g \sum_{y \in V} \eta_i \eta_y K_{yi} W_{yj}(\omega) \right\rvert
      &\le 0.02606\, g E(g), \label{eq:pointwise-mixed} \\
    \abs{Z_{ij}(\omega)} \le C_1 g,
    \qquad
    \mathcal{D}_{H(g,0)}\bigl(\omega, M(f)\bigr) &\le C_1 g^2 \sum_{i \in V} f_i^2, \label{eq:dirichlet-weak} \\
    \left\lvert \omega\bigl(\mathcal{S}_a(i) S_j^z\bigr) - \left(Z_{ij}(\omega) + \frac{a g}{8} W_{ij}(\omega)\right) \right\rvert
      &\le C_2 g a^2. \label{eq:slab-fit}
  \end{align}
\end{enumerate}
\end{theorem}

\subsection{Reflection positivity and Gaussian domination}\label{subsec:rp-modes}

Theorem~\ref{thm:weak-rkky} proves that the physical weak-coupling ground state nearly minimizes \(H_K^{\rkky}\), but passing from energy bounds to long-range N\'eel order requires infrared bounds on spin fluctuations~\cite{Frohlich1976,Dyson1978,Frohlich1978}. We establish reflection positivity at two distinct, complementary levels.

\paragraph{Effective RKKY reflection positivity and spectral modal inequalities.}
Suppose a finite bipartite graph \(V\) is partitioned by a separating reflection plane into bijective halves \((\ell_i, r_i)_{i \in W}\) with \(\eta_{r_i} = -\eta_{\ell_i}\), internal gauge signs \(\sigma_i = \pm 1\) satisfying \(J_{r_i r_j} = \sigma_i \sigma_j J_{\ell_i \ell_j}\), bond matching \(J_{\ell_i r_j} = 0\) for \(i \ne j\), and positivity \(\eta_{\ell_i} \sigma_i J_{\ell_i r_i} \ge 0\). A finite resolvent Schur-product identity shows that the cross-mirror block \((K^{(d)}_{\ell_i r_j})_{i,j \in W}\) is positive semidefinite at every \(d > 0\) (even when \(J\) has zero modes). For any real field \(f : V \to \R\), define the deformed RKKY Hamiltonian
\begin{equation}\label{eq:bent-spin}
  H_{K,f}^{\rkky}
  = H_K^{\rkky}
    + \sum_{i, j \in V} K_{ij} (f_j - f_i)
      \left(\eta_i S_i^z - \frac{f_i}{2}\,\Id\right).
\end{equation}
Working directly in the full eight-state local space with spin reversal on the reflected half and splitting a reshaped wavefunction \(X\) via the positive square roots of \(X X^\mathsf{T}\) and \(X^\mathsf{T} X\) (as in~\cite{Kennedy1988AF}) gives the single-cut reflection inequality \(E_{\min}(H_{K, a}^{\rkky}) + E_{\min}(H_{K, b}^{\rkky}) \le 2 E_{\min}(H_{K, f}^{\rkky})\), where \(a, b\) are the two equal-sign mirror reflections of \(f\) (\(a_{\ell_i} = a_{r_i} = f_{\ell_i}\) and \(b_{\ell_i} = b_{r_i} = f_{r_i}\)). Iterating across all coordinate mirror planes on \(\Lambda_m^{\cub}\) gives exact Gaussian domination \(E_{\min}(H_K^{\rkky}) \le E_{\min}(H_{K, f}^{\rkky})\) for every \(f\) and \(d > 0\). On the honeycomb torus \(\Lambda_L^{\hc}\), excising a seam strip into a reflection-symmetric rectangular panel and bounding the resolvent perturbation yields asymptotic Gaussian domination: for every \(d > 0\) and \(\varepsilon > 0\), there exists \(N_0\) independent of \(f\) such that \(E_{\min}(H_K^{\rkky}) - \varepsilon \abs{\Lambda_L^{\hc}} \le E_{\min}(H_{K, f}^{\rkky})\) for all \(L \ge N_0\).

Integrating independent unit Gaussian measurement noise over an arbitrary finite family of test fields \((F_k, G_k)\) without discarding off-diagonal elements converts Gaussian domination into a multi-output readout inequality for any isotropic state (i.e.\ \(\omega([S_\tot^+, X]) = 0\)). For any general isotropic state and any involutive bipartite matching carrying fraction \(w \in [0, 1/2]\) of \(M_{\mathrm{off}}(K)\), a dimer trial state enhances the off-site moment to \(O_{\mathrm{off}}(K, \eta, \omega) \ge \frac{1 + w^2/(1 - w)}{12} M_{\mathrm{off}}(K) - \frac{2}{3}\bigl(\omega(H_K^{\rkky}) - E_{\min}(H_K^{\rkky})\bigr)\). Combining this with~\eqref{eq:rkky-excess} and exact fourth-moment hopping sums (\(15\) on the honeycomb and \(42\) on the \(\pi\)-flux cube), every \emph{half-filled ground state} \(\omega\) of \(H(o, J, g, 0)\) at \(u = 0\), \(0 < g \le 2^{-22}\), and \(K = K^{(g/20)}\) obeys
\begin{equation}\label{eq:dimer-excess}
  O_{\mathrm{off}}(K, \eta, \omega) \ge \frac{M_{\mathrm{off}}(K)}{12} + \begin{cases}
    0.000037\, N & \text{on }\Lambda_L^{\hc}\text{ for }(L+3)g \ge 80000,\\
    0.000009\, N & \text{on every }\Lambda_m^{\cub}.
  \end{cases}
\end{equation}
We thus obtain the spectral modal inequality in any real orthonormal eigenbasis \((U_k, e_k)\) of the exchange Laplacian \((L_K u)_i = \sum_j K_{ij}(u_i - u_j)\). Writing \(D = M_{\mathrm{off}}(K)/N\), \(B = O_{\mathrm{off}}(K, \eta, \omega)\), mode spin mass \(s_k = \omega\bigl(M(\eta U_k)^2\bigr)\), and mode transverse load \(r_k = \sum_{i,j} K_{ij} \eta_i \eta_j W_{ij}(\omega) (U_{ki}\eta_i - U_{kj}\eta_j)^2\):

\begin{theorem}[Spectral modal bounds at weak coupling]\label{thm:modal}
Fix \(0 < g \le 2^{-22}\) and set \(K = K^{(g/20)}\). Let \(\delta = 0.05328 N E(g)\) on any \(\pi\)-flux cubic torus \(\Lambda_m^{\cub}\), or \(\delta = N(0.05328 E(g) + \varepsilon)\) on \(\Lambda_L^{\hc}\) for any \(\varepsilon > 0\) and all sufficiently large \(L \ge N_0(g, \varepsilon)\). Then for every half-filled ground state \(\omega\) of \(H(g, 0)\) and every orthonormal eigenbasis \((U_k, e_k)\) of \(L_K\), one has \(e_k, s_k, r_k \ge 0\), \(r_k \le 4 B / N\), the exact sum rules
\begin{equation}\label{eq:modal-sums}
  \sum_k s_k = \frac{N}{4},
  \qquad
  \sum_k (D - e_k) s_k = B,
  \qquad
  \sum_k r_k = 2 B,
\end{equation}
and the optimized surplus inequality
\begin{equation}\label{eq:modal-surplus}
  \sum_k \frac{\max\bigl(0,\; e_k s_k - \tfrac{1}{2}\sqrt{e_k r_k}\bigr)^2}{2 e_k s_k} \le \delta
\end{equation}
(with \(0/0 = 0\)), together with the variational inequality
\(\sum_k w_k s_k \le \delta + \sum_k \sqrt{e_k c_k}\bigl(\frac{w_k}{e_k} + 2\frac{w_k^2}{e_k^2}\bigr)\bigl(\frac{1}{2} + \frac{r_k}{8 c_k}\bigr)\)
for all \(0 \le w_k \le e_k / 2\) and \(c_k > 0\).
\end{theorem}

\paragraph{Direct interacting-fermion reflection positivity and two-time transfer bounds.}
To control the mode loads and pass to infinite spatial separation without losing control of the fermion sector, we also prove reflection positivity \emph{directly} for the full interacting Hamiltonian \(H(o, J, g, u)\). Following the fermionic reflection-positivity framework for half-filled hopping and flux phases~\cite{Lieb1994,Macris1996}, reversing the Jordan--Wigner order on one half of an admissible mirror cut \((\ell_i, r_i)_{i \in W}\), applying a doublon parity sign, and performing a particle-hole exchange with localized-spin reversal on the other half proves both the static ground-energy and partition-function inequalities for \(H + M(f) + \sum_i k_i s_i^z\) at every \(\beta \ge 0\) under sign-reversing mirror copies of both fields (\(a_{\ell_i} = -a_{r_i} = f_{\ell_i}\) and \(b_{\ell_i} = -b_{r_i} = -f_{r_i}\), and similarly for \(k\)). Passing to imaginary-time intervals of width \(a > 0\) with \(B = e^{-a H/2}\), there exists a single symmetric transfer matrix family \(P(v)\) such that \(P(0) = B^2\), its directional derivative at \(v = 0\) is \(B\bigl(\sum_i v_i \mathcal{S}_a(i)\bigr) B\), and across every admissible signed mirror cut with crossing weights \(D_i = \eta_{\ell_i} \sigma_i J_{\ell_i r_i} \ge 0\), whenever the fields \((f, b, c, k)\) satisfy the antisymmetric-copy and seam-shift relations
\begin{equation}\label{eq:slab-wall-fields}
  f_{\ell_i} = b_{\ell_i} + k_i D_i,
  \qquad
  f_{r_i} = c_{r_i} + k_i D_i,
  \qquad
  b_{r_i} = -b_{\ell_i},
  \qquad
  c_{\ell_i} = -c_{r_i},
\end{equation}
its trace powers satisfy
\begin{equation}\label{eq:slab-wall}
  \Tr\bigl(P(f)^n\bigr)^2 \le \exp\!\left(\frac{n}{a^2}\sum_{i \in W} k_i^2\right) \Tr\bigl(P(b)^n\bigr)\,\Tr\bigl(P(c)^n\bigr)
  \qquad (\forall n \ge 1).
\end{equation}
Iterating across all spatial cuts on the \(\pi\)-flux cube yields full Gaussian domination for gradient fields \(v_i = \eta_i \sum_j J_{ij}^2 (f_i - f_j)\), and expanding to second order yields volume-independent interacting mixed infrared bounds at both \(T = 0\) and \(T > 0\):

\begin{theorem}[Interacting mixed infrared bounds on the \(\pi\)-flux cube]\label{thm:cube-mixed}
Let \(m \in \Nat\), \(g > 0\), \(u \ge 0\) with \(3g/4 + u/2 \le 1\), and \(0 < a \le 1/512\). For any real potential \(f : \Lambda_m^{\cub} \to \R\), set
\[
  Y(f) = \sum_{i \in \Lambda_m^{\cub}} \left(\eta_i \sum_{j \in \Lambda_m^{\cub}} (J_{ij}^{\cub})^2 (f_i - f_j)\right) \mathcal{S}_a(i),
  \qquad
  \mathcal{E}(f) = \frac{1}{2}\sum_{i,j \in \Lambda_m^{\cub}} \bigl(J_{ij}^{\cub}(f_i - f_j)\bigr)^2.
\]
\begin{enumerate}
  \item \emph{Zero temperature.} For every half-filled ground state \(\omega\) of \(H(o, J^{\cub}, g, u)\) and every real matrix \(B\), \(E_0 = \omega(B^\mathsf{T}[H, B]) \ge 0\) and
  \begin{equation}\label{eq:cube-mixed-zero}
    \omega\bigl(Y(f) B\bigr)^2 \le \left(\frac{1}{2a} + 48 a\right) \mathcal{E}(f)\, E_0.
  \end{equation}
  \item \emph{Positive temperature.} For every \(T > 0\) and integer \(n \ge 0\) satisfying \((n + 1) a T = 1\), the symmetric grand-canonical state \(\omega = \omega_{H, T}^{\gr}\) satisfies, for every real symmetric matrix \(B = B^\mathsf{T}\), \(E_T = \mathcal{D}_H(\omega, B) + 2 T\, \omega(B^2) \ge 0\) and
  \begin{equation}\label{eq:cube-mixed-thermal}
    \omega\bigl(Y(f) B\bigr)^2 \le \left(\frac{1}{2a} + 48 a\right) \mathcal{E}(f)\, E_T.
  \end{equation}
\end{enumerate}
\end{theorem}

\noindent
Notice that for every \(T > 0\) one can select an integer \(n \ge 0\) such that \((n + 1) a T = 1\) with \((512 + T)^{-1} \le a \le 1/512\), and all constants in~\eqref{eq:cube-mixed-zero}--\eqref{eq:cube-mixed-thermal} are completely independent of the box size \(m\).

\section{Zero-Temperature RKKY N\'eel Order on the Honeycomb Lattice}\label{sec:honeycomb}

On the two-dimensional zero-flux honeycomb lattice, the free conduction band hosts massless Dirac cones at the Brillouin-zone corners, so the density of states vanishes linearly at half filling. Heuristically, the bare local susceptibility remains finite and weak Kondo exchange \(g > 0\) is perturbatively irrelevant for single-impurity screening~\cite{Withoff1990}, while still mediating long-range antiferromagnetic RKKY exchange across the two sublattices~\cite{Saremi2007}. In this section we turn the interacting mixed infrared bounds of Section~\ref{sec:rkky} into a rigorous proof of zero-temperature N\'eel long-range order at every fixed coupling \(0 < g \le 2^{-22}\) at \(u = 0\).

\subsection{Real-space transfer from cell variances to pointwise limits}\label{subsec:honey-transfer}

Unlike the \(\pi\)-flux cube, the periodic honeycomb torus does not admit a family of signed reflection-positivity cuts across all three bond directions simultaneously without introducing a seam perturbation. Passing first to rectangular honeycomb panels with a signed seam and bounding the boundary discrepancy yields static Gaussian bounds on the original periodic tori \(\Lambda_L^{\hc}\) with an arbitrarily small error per site. Writing \(v_i = \eta_i \sum_j (J_{ij}^{\hc})^2 F_{ij}\) and \(Y(F) = \sum_i v_i \mathcal{S}_a(i)\) for any antisymmetric edge weight \(F_{ij} = -F_{ji}\) (and specializing to \(F_{ij} = f_i - f_j\) for a site potential \(f\)), for every \(g, u \ge 0\) with \(3g/4 + u/2 \le 1\), \(0 < a \le 1/256\), and \(\varepsilon > 0\), there exists \(N_0\) such that for all \(L \ge N_0\), every injective site ordering \(o\), all real potentials \(\abs{f_i} \le 1/600\) (with \(F_{ij} = f_i - f_j\)) and more generally all antisymmetric edge weights \(\abs{F_{ij}} \le 1/300\), and every state \(\omega\),
\begin{equation}\label{eq:honey-static-slab}
  \omega\bigl(Y(F)\bigr)
  \le \left(\frac{1}{4 a^2} + 48\right)\sum_{i,j} (J_{ij}^{\hc} F_{ij})^2
      + a\bigl(\omega(H) - E_{\min}(H)\bigr)
      + \varepsilon \abs{\Lambda_L^{\hc}}.
\end{equation}
Testing on local finite-support probes of bounded size \(k > 0\) with the canonical site ordering then yields a volume-uniform local mixed infrared bound on \(\Lambda_L^{\hc}\): for any \(g > 0\), \(u \ge 0\) with \(3g/4 + u/2 \le 1\), \(0 < a \le 1/256\), \(k > 0\), and \(\varepsilon > 0\), there exists \(N_0\) such that for all \(L \ge N_0\), every half-filled ground state \(\omega\), every subset \(U \subset \Lambda_L^{\hc}\) of cardinality at most \(k\), every antisymmetric \(F\) supported on \(U\) with \(\abs{F_{ij}} \le k\) and \(\sum_i \abs{v_i} \le k\), and every profile \(f\) supported on \(U\) with \(\sum_i \abs{f_i} \le k\),
\begin{equation}\label{eq:honey-local-mixed}
  \omega\bigl(Y(F) M(f)\bigr)^2
  \le \left(\frac{1}{4 a^2} + 48\right)
      \left(\sum_{i,j} (J_{ij}^{\hc} F_{ij})^2\right)
      a\,\mathcal{D}_H\bigl(\omega, M(f)\bigr)
      + \varepsilon.
\end{equation}

Because~\eqref{eq:honey-local-mixed} controls convolutions of edge differences uniformly in the separation between probes, real-space square doubling transfers the cell-variance limit \(b = \lim_{R\to\infty} V_R(W)\) of Proposition~\ref{prop:bulk-limits} directly to a common \emph{pointwise} infinite-distance limit across all sublattice pairs, with an explicit rate and stability under pointwise limits:

\begin{theorem}[Pointwise infinite-distance transfer on the honeycomb lattice]\label{thm:honey-distance}
Let \(u = 0\).
\begin{enumerate}
  \item For every \(0 < g \le 1\) and every thermodynamic spin-correlation limit \(W\) on \(\Lambda_\infty^{\hc}\), there exists \(b \in [0, 1/4]\) such that \(V_R(W) \to b\) as \(R \to \infty\), every reference site \(i \in \Lambda_\infty^{\hc}\) obeys
  \begin{equation}\label{eq:honey-pointwise}
    \lim_{j \to \infty} \eta_i \eta_j W_{ij} = b,
  \end{equation}
  and for all \(0 < a \le 1/512\) and every integer \(R \ge 1\),
  \begin{equation}\label{eq:honey-rate}
    0 \le V_R(W) - b \le \frac{8\sqrt{645120 / a^3}}{R} + 1210500\, a.
  \end{equation}
  \item If \((g_n)_{n \ge 0}\) is any sequence in \((0, 1]\) with bulk limits \(Y_n\) at coupling \(g_n\) converging pointwise to a kernel \(W\), then the corresponding asymptotic limits \(c_n = \lim_{R\to\infty} V_R(Y_n)\) converge to \(b = \lim_{R\to\infty} V_R(W)\) and \(\lim_{j\to\infty} \eta_i \eta_j W_{ij} = b\) for all \(i\).
\end{enumerate}
\end{theorem}

\noindent
Thus, once a strictly positive lower bound on the zero-mode correlation weight is established along the defining subsequence of \(W\), Theorem~\ref{thm:honey-distance} immediately upgrades it to a common pointwise staggered limit \(\eta_i \eta_j W_{ij} \to b > 0\) as \(j\) leaves finite sets (for each fixed \(i\)), without requiring any translation averaging in the final statement.

\subsection{Kernel windows and certified mode summation}\label{subsec:honey-cert}

For any frequency cutoff \(d > 0\) and honeycomb torus \(\Lambda_L^{\hc}\) (\(N = 2(L+3)^2\)), set \(K = K^{(d)}\), let \(A = N^{-1}\sum_{i,j} K_{ij}\) be the total kernel mass per site, and let \(D = M_{\mathrm{off}}(K)/N = A - K_{xx}\) be the off-site mass per site. Because \(K\) commutes with the squared nearest-neighbor Markov walk operator \(T^2\) where \(T = \frac{1}{3} J^{\hc}\), there exists a joint real orthonormal eigenbasis \((U_i, e_i, \tau_i)\) satisfying \(L_K U_i = e_i U_i\) and \(T^2 U_i = \tau_i U_i\). Write \(y_i = e_i / D\), \(p_i = 1 - y_i\), and \(z_i = \sqrt{1 - \tau_i} \in [0, 1]\).

\begin{proposition}[Honeycomb kernel windows and joint dispersion bounds]\label{prop:honey-dispersion}
Let \(0 < d \le 1/(8 \times 10^7)\) and \((L + 3) d \ge 10^6\), and set \(K = K^{(d)}\) on \(\Lambda_L^{\hc}\) with \(A, D, e_i, \tau_i, y_i, z_i\) defined from \(K^{(d)}\) as above. Then for every site \(x \in \Lambda_L^{\hc}\):
\begin{enumerate}
  \item The kernel mass, diagonal, off-site sum, and nearest-neighbor bond weight satisfy
  \begin{equation}\label{eq:honey-kernel-window}
    \begin{aligned}
      0.22384 &\le A \le 0.2243, &
      0.0901 &\le K_{xx} \le 0.09106, \\
      0.13278 &\le D \le 0.1342, &
      0.01949 &\le K_{x, y} \le 0.01959 \quad (\text{nearest neighbors } x, y).
    \end{aligned}
  \end{equation}
  \item A joint orthonormal eigenbasis \((U_i, e_i, \tau_i)\) of \((L_K, T^2)\) exists, and in every such eigenbasis every mode satisfies \(0 \le \tau_i \le 1\), \(y_i \ge 0.435(1 - \sqrt{\tau_i})\), the simultaneous radial lower bounds
  \begin{equation}\label{eq:honey-radial}
    \begin{aligned}
      1/20000 \le z_i \le 0.008 &\implies y_i \ge 0.689\, z_i,\\
      1/20000 \le z_i \le 0.1   &\implies y_i \ge 0.485\, z_i,\\
      1/20000 \le z_i \le 0.25  &\implies y_i \ge 0.245\, z_i,
    \end{aligned}
  \end{equation}
  and the infrared cutoff inequality (with walk exponent \(m = 54000\))
  \begin{equation}\label{eq:honey-cutoff-ineq}
    \max\!\left(0,\; 1 - y_i - \frac{y_i}{2 \times 0.00225}\right)
    \le \left(1 - \frac{e_i}{A}\right)^2 \tau_i^{54000} + 0.000135.
  \end{equation}
\end{enumerate}
\end{proposition}

Now fix \(0 < g \le 2^{-22}\) at \(u = 0\) and specialize to \(d = g/20 \le 1/(8 \times 10^7)\), so \(K = K^{(g/20)}\). For any \(q > 0\), define the modal penalty function
\[
  \Phi_q(y) = \begin{cases}
    \dfrac{\sqrt{y}}{q}\!\left(1 - \sqrt{1 - \dfrac{2 q}{y}\min\!\left(\max(0, 1 - y),\, \dfrac{y}{2 q}\right)}\right) & (y > 0),\\[10pt]
    0 & (y \le 0),
  \end{cases}
\]
whose continuous extension \(\Phi_q(0) = 0\) assigns zero penalty to the constant zero mode \(e_i = 0\) of \(L_K\). Combining Theorem~\ref{thm:modal}, the dimer enhancement~\eqref{eq:dimer-excess}, and the local mixed infrared bound~\eqref{eq:honey-local-mixed} yields a general parameterized infrared lower bound on the pointwise limit \(b\) of any bulk limit \(W\): for every integer \(m > 1\), \(0 < a \le 1/256\), \(q > 0\), \(\varepsilon > 0\), and \(M \in \Nat\), there exists \(L \ge M\) with \(0.0333 \le D \le A \le 0.338\) such that in every joint eigenbasis \((U_i, e_i, \tau_i)\) and for every \(r \ge 0\) satisfying \(\max(0, 1 - y_i - y_i/(2q)) \le (1 - e_i/A)^2 \tau_i^m + r\) for all \(i\),
\begin{equation}\label{eq:honey-infrared}
  b \ge c - \frac{\sqrt{c}}{N}\sum_{i \in \Lambda_L^{\hc}} \Phi_q(y_i)
        - \frac{0.05328\, E(g) + \varepsilon}{q D}
        - \frac{r}{4}
        - \mathcal{E}_{\mathrm{slab}}(a, m, g, \varepsilon),
\end{equation}
where \(c = \frac{1}{12} + \frac{0.000037}{D}\) and
\(\mathcal{E}_{\mathrm{slab}} = \bigl(v R_m + 2(0.02606\, E(g) + 5.83 a^2) + a/32 + \varepsilon\bigr)/A\)
with \(v = \sqrt{(1/(6a) + 32a)\bigl((A - D)/4 + D c + 0.02606\, E(g)\bigr)}\) and \(R_m = \half\bigl(\frac{5\sqrt{2}}{6\sqrt{m - 1}} + \frac{5}{12 m}\bigr)\). Specializing~\eqref{eq:honey-infrared} to \(q = 0.00225\), \(m = 54000\), \(a = 1/256\), and \(r = 0.000135\) via Proposition~\ref{prop:honey-dispersion} gives the explicit mode-sum reduction: for every \(M \in \Nat\), there exists \(L \ge M\) such that in every joint eigenbasis,
\begin{equation}\label{eq:honey-price}
  b \ge 0.0542 - \frac{0.2892}{N} \sum_{i \in \Lambda_L^{\hc}} \Phi_{0.00225}\!\left(\frac{e_i}{D}\right).
\end{equation}

To obtain a comfortable positive lower bound on \(b\) without losing margin in the unshifted mode sum~\eqref{eq:honey-price}, the final proof modifies the variational summation directly rather than bounding the right-hand side of~\eqref{eq:honey-price}. On sufficiently large tori it first tightens the dimer lower bound to normalized off-site moment \(C = O_{\mathrm{off}}(K, \eta, \omega)/(N D) \ge 0.08535\), replaces \(p_i = 1 - y_i\) by the shifted weight \((p_i + 0.3)/1.3 = 1 - y_i/1.3\) (whose spin average is \((C + 0.075)/1.3\)), normalizes the mode loads to \(\widehat{r}_i = r_i / (4 D C)\), and evaluates the shifted normalized penalty \(\Psi(y) = \frac{1}{\sqrt{1.3}}\,\Phi_{q/1.3}(y/1.3)\) at \(q = 0.00225\). Moments of \(p_i^2\) and \(p_i^3\) are bounded by \(0.081\) and \(0.03\), while even-step sublattice preservation bounds \(\langle \tau^n \widehat{r} \rangle \le 5/(6(4n + 1))\) for \(1 \le n \le 20000\). Combining six powers of \(\tau\), analytic polynomial bounds, and a finite \(177\)-interval rational certificate covering \(0 \le y < 1/4\) (verified purely by exact integer arithmetic) certifies the weighted average \(N^{-1}\sum_i \sqrt{\widehat{r}_i}\,\Psi(y_i) \le 0.31231\). Multiplying by \(\sqrt{C}\) and substituting the corresponding slab error \(\mathcal{E}_{\mathrm{slab}}(C)\) (defined by the same formula as \(\mathcal{E}_{\mathrm{slab}}\) above, but with \(v_C = \sqrt{(1/(6a) + 32a)\bigl((A - D)/4 + D C + 0.02606\, E(g)\bigr)}\) and \(\varepsilon = 10^{-10}\)) yields
\begin{equation}\label{eq:honey-final-lower}
  b \ge \frac{C + 0.075}{1.3} - 0.31231 \sqrt{C}
        - \frac{0.05328\, E(g) + 10^{-10}}{0.00225\, D}
        - \frac{0.000135}{4}
        - \mathcal{E}_{\mathrm{slab}}(C),
\end{equation}
where the third term is certified at most \(0.014268\) and the remaining infrared and slab terms at \(m = 54000, a = 1/256\) leave a strictly positive residue \(b \ge 0.0026\).

\subsection{Long-range N\'eel order at fixed weak coupling}\label{subsec:honey-neel}

Assembling the subsequence comparison along the very subsequence defining \(W\) establishes zero-temperature RKKY antiferromagnetism on the zero-flux honeycomb lattice:

\begin{theorem}[Zero-temperature RKKY N\'eel order on the honeycomb lattice]\label{thm:honey-neel}
Let \(u = 0\) and fix any exchange coupling \(0 < g \le 2^{-22}\). On the zero-flux honeycomb lattice \(\Lambda_\infty^{\hc}\) (with the same canonical Hamiltonian as Theorems~\ref{thm:uniform-gaps} and~\ref{thm:plateau-decay}), thermodynamic ground-state spin-correlation limits \(W\) exist, and for every such limit \(W\) there exists a constant \(b\) satisfying
\begin{equation}\label{eq:honey-neel}
  0.0026 \le b \le \frac{1}{4},
  \qquad
  \lim_{j \to \infty} \eta_i^{\hc} \eta_j^{\hc}\, W_{ij} = b
  \qquad (\forall i \in \Lambda_\infty^{\hc}).
\end{equation}
\end{theorem}

\noindent
Comparing Theorem~\ref{thm:honey-neel} (\(b \ge 0.0026\) for \(0 < g \le 2^{-22}\)) with Theorem~\ref{thm:plateau-decay} (\(b = 0\) and \(W_{ij} \to 0\) for \(g \ge 9\)) rigorously separates two distinct zero-temperature regimes on the exact same pure \(J_H = 0\) honeycomb Kondo lattice Hamiltonian: an electron-mediated RKKY N\'eel antiferromagnet at weak coupling and a gapped Kondo singlet insulator at strong coupling. Different thermodynamic subsequences are allowed to yield different values of \(b \in [0.0026, 1/4]\), and proving the location, uniqueness, or nonanalyticity of a sharp critical coupling inside \((2^{-22}, 9)\) remains open.

\section{Finite-Temperature Ordering and Thermal Bounds on the \texorpdfstring{\(\pi\)}{pi}-Flux Cube}\label{sec:cubic}

Whereas spontaneous magnetic ordering at positive temperature is excluded in one and two dimensions under standard short-range and continuous spin-rotation invariance assumptions, including for Kondo lattices~\cite{Mermin1966,Proetto1983}, in three spatial dimensions continuous \(SU(2)\) spin symmetry can break spontaneously at strictly positive temperature \(T > 0\)~\cite{Dyson1978}. Because the induced RKKY exchange scales as \(g^2\) while the electronic hopping is \(O(1)\), Doniach's physical picture predicts a N\'eel critical temperature scaling as \(T_c(g, u) \asymp g^2\) at weak coupling. Proving both sides of this scaling law is essential: a lower bound \(T_c \ge c_- g^2\) proves that conduction electrons drive finite-temperature antiferromagnetism, while an upper bound \(T_c \le c_+ g^2\) (rather than a trivial \(O(1)\) high-temperature bound) proves that the ordering temperature genuinely tracks the \(O(g^2)\) RKKY energy scale. In this section we establish both bounds unconditionally on the \(\pi\)-flux cubic lattice \(\Lambda_m^{\cub}\), both at \(u = 0\) and under finite centered Hubbard repulsion \(0 \le u \le g/8\), together with a grand-canonical sitewise Curie response bound and vanishing normalized localized-spin second moments in both ensembles.

\subsection{Spontaneous magnetization in the low-temperature window}\label{subsec:cube-order}

For \(g, u \ge 0\), \(T > 0\), staggered field \(h \in \R\), and ensemble index \(\nu \in \{\can, \gr\}\), define the finite-volume free energy per site on \(\Lambda_m^{\cub}\) (\(N_m = (4m + 6)^3\)):
\begin{equation}\label{eq:free-box}
  f_m^{\nu}(g, u, T, h)
  = -\frac{T}{N_m}\log Z^{\nu}\!\bigl(H(o, J^{\cub}, g, u) - h M(\eta^{\cub}),\; T\bigr).
\end{equation}
First, reflection positivity of the interacting Gibbs trace immediately controls the relative weight of the two ensembles and the sign of thermal spin correlations across the entire parameter space: for all \(m \in \Nat\), \(g, u \ge 0\), and \(T > 0\),
\begin{equation}\label{eq:cube-thermal-sign}
  Z^{\gr}(H, T) \le (N_m + 1)\, Z^{\can}(H, T),
  \quad
  \eta_i^{\cub}\eta_j^{\cub}\,\omega_{H, T}^{\can/\gr}(S_i^z S_j^z) \ge 0
  \quad (\forall i, j \in \Lambda_m^{\cub}).
\end{equation}

Second, extending the spectral modal inequality of Theorem~\ref{thm:modal} to positive temperature \(0 < T \le g/40\) (at \(0 < g \le 2^{-22}, u = 0\)) yields a simultaneous thermal readout bound in any orthonormal eigenbasis \((P_k, e_k)\) of the exchange Laplacian of \(K = K^{(g/20)}\): for any mode weights \(f_k, v_k \in \R\) such that \(x_k = e_k(f_k v_k - \half (f_k v_k)^2) - \frac{T}{2 g^2} f_k^2\) satisfies the row-sum condition \(\sum_j \abs{\sum_k x_k P_{ki} P_{kj}} \le 100\) for every site \(i\),
\begin{equation}\label{eq:cube-thermal-modes}
  \sum_k \left(
    x_k\, s_k(\omega)
    - \frac{f_k^2}{8}\, r_k(\omega)
    - \frac{e_k v_k^2}{2}
  \right)
  \le 0.05328\, N_m E(g),
\end{equation}
where \(\omega = \omega_{H(g, 0), T}^{\gr}\). Third, an integer-certified evaluation of the \(\pi\)-flux cubic cutoff kernel at \(0 < d \le 10^{-15}\) yields tight asymptotic windows on all sufficiently large tori \(\Lambda_m^{\cub}\):
\begin{equation}\label{eq:cube-kernel-window}
  \begin{aligned}
    0.113805 &\le \sum_{i} K_{i0}^{(d)} \le 0.11384, &
    0.054012 &\le K_{00}^{(d)} \le 0.054037, \\
    0.059768 &\le \sum_{i \ne 0} K_{i0}^{(d)} \le 0.059828, &
    K_{\pm e_a, 0}^{(d)} &\ge 0.008045526 \quad (a \in \{1, 2, 3\}),
  \end{aligned}
\end{equation}
together with a \(1024\)-site local block \(B \subset \Lambda_m^{\cub} \setminus \{0\}\) inside the coordinate cube \(\norm{x}_\infty \le 8\) capturing off-site exchange weight \(\sum_{i \in B} K_{i0}^{(d)} \ge 0.059105652\) (more than \(98.7\%\) of the total off-site mass).

Combining a strengthened multiplier variant of~\eqref{eq:cube-thermal-modes} (allowing independent multipliers \(x_k \le e_k(f_k v_k - \half(f_k v_k)^2) - \frac{T}{2 g^2} f_k^2\) whose matrix obeys the absolute row-sum bound \(\le 100\), since eigenvalue-wise domination does not automatically preserve absolute row sums), the kernel windows~\eqref{eq:cube-kernel-window}, and the finite-temperature interacting mixed infrared bound~\eqref{eq:cube-mixed-thermal} on a time grid \((n + 1) a T = 1\) with \(0 < a \le 1/1400\) establishes long-range N\'eel order uniformly across \(0 < T \le g^2 / 160\), while box tiling establishes the thermodynamic free energy and spontaneous magnetization in both ensembles:

\begin{theorem}[Thermodynamic free energy and low-temperature N\'eel order at \(u = 0\)]\label{thm:cube-spontaneous}
Let \(g \ge 0\), \(u \ge 0\), and \(T > 0\).
\begin{enumerate}
  \item \emph{Ensemble equivalence and spontaneous magnetization.} For every staggered field \(h \in \R\), both \(f_m^{\can}(g, u, T, h)\) and \(f_m^{\gr}(g, u, T, h)\) converge as \(m \to \infty\) to a common thermodynamic free energy \(f(g, u, T, h)\). The spontaneous staggered magnetization
  \begin{equation}\label{eq:cube-mag-def}
    m(g, u, T) = \lim_{h \downarrow 0} \frac{f(g, u, T, 0) - f(g, u, T, h)}{h}
  \end{equation}
  exists and lies in \([0, 1/2]\).
  \item \emph{Uniform low-temperature ordering at \(u = 0\).} If \(u = 0\) and \(0 < g \le 2^{-62}\), then there exists \(m_0 = m_0(g)\) (independent of \(T\)) such that for all \(m \ge m_0\) and all \(0 < T \le g^2/160\),
  \begin{equation}\label{eq:cube-grand-order}
    \frac{\omega_{H(g,0), T}^{\gr}\!\bigl(M(\eta^{\cub})^2\bigr)}{N_m^2} \ge 0.0004.
  \end{equation}
  Moreover, for every fixed \(h > 0\), all sufficiently large \(m\) (uniformly in \(0 < T \le g^2/160\)), and both ensembles \(\nu \in \{\can, \gr\}\), \(f_m^{\nu}(g, 0, T, 0) - f_m^{\nu}(g, 0, T, h) \ge 0.00012\, h\), whence
  \begin{equation}\label{eq:cube-spont-lower}
    m(g, 0, T) \ge 0.00012
    \qquad (\forall\, 0 < T \le g^2/160).
  \end{equation}
\end{enumerate}
\end{theorem}

\noindent
Notice the order of limits in~\eqref{eq:cube-mag-def}: at fixed \((g, u, T)\), the thermodynamic limit \(m \to \infty\) is taken at fixed staggered field \(h > 0\) \emph{before} sending \(h \downarrow 0\). Moreover, the finite-volume threshold \(m_0(g)\) in~\eqref{eq:cube-grand-order} is uniform all the way down to arbitrarily small positive temperature \(T \downarrow 0\).

\subsection{Stability under on-site Hubbard repulsion}\label{subsec:cube-hubbard}

Turning on centered on-site Hubbard repulsion \(u > 0\) introduces quartic electron-electron interactions that couple directly into the conduction band. To extend the low-temperature ordering proof to \(0 \le u \le g/8\) at \(0 < g \le 2^{-72}\), we hold \(u\) fixed throughout the exchange interpolation \(s \in [0, g]\) (using fixed cutoff \(d = g/20\), band parameter \(10/g\), and uniform commutator bounds \(2g\)). At the \(s = 0\) endpoint, the repulsive electronic free energy (studied independently in the weak-coupling half-filled \(\pi\)-flux regime~\cite{Kashima2017}) and the localized-spin free energy decouple, so subtracting the comparison-kernel and cutoff-kernel endpoints cancels the repulsive electronic free energy identically. Meanwhile, the quadratic slab fit retains the exact factor \(1 - a u / 4\) for \(0 < a \le 1/1400\) with remainder at most \(11.5\, g a^2\), and the grand-canonical mixed-correlation error for \(0 < T \le g/40\) (including the opposite-spin density term proportional to \(2 u\)) is at most \(4 \times 10^{-18} g\). This yields the exact same ordering lower bounds across the entire linear repulsion sector \(0 \le u \le g/8\):

\begin{theorem}[Low-temperature ordering with Hubbard repulsion]\label{thm:cube-hubbard-order}
For every \(0 < g \le 2^{-72}\) and every \(0 \le u \le g/8\):
\begin{enumerate}
  \item For all sufficiently large \(m\) and all \(0 < T \le g^2/160\),
  \[
    \frac{\omega_{H(g, u), T}^{\gr}\!\bigl(M(\eta^{\cub})^2\bigr)}{N_m^2} \ge 0.0004.
  \]
  \item For every \(0 < T \le g^2/160\), the thermodynamic spontaneous staggered magnetization satisfies \(m(g, u, T) \ge 0.00012\).
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.65,6.25);

  \fill[neelfill]
    (1.15,0.95) -- (1.15,3.375) -- (3.275,4.075) -- (3.275,0.95) -- cycle;

  \fill[neelink,fill opacity=0.14]
    (1.15,0.95) -- (3.275,2.350) -- (3.275,0.95) -- cycle;

  \fill[kondofill]
    (9.056,0.95) rectangle (9.65,6.25);

  \draw[kondoink,line width=1.25pt] (9.056,0.95) -- (9.056,6.25);

  \draw[neelink,line width=1.25pt] (1.15,3.375) -- (3.275,4.075) -- (3.275,0.95);
  \fill[neelink] (3.275,4.075) circle (1.8pt);

  \draw[accentink,densely dashed,line width=1.0pt] (1.15,0.95) -- (3.275,2.350);
  \fill[accentink] (3.275,2.350) circle (1.6pt);

  \draw[midgray,dotted,line width=0.65pt] (1.15,4.075) -- (3.275,4.075);

  \node[anchor=west,font=\scriptsize\bfseries,text=neelink,align=left] at (3.52,4.68)
    {Repulsive RKKY window\\[-1pt]\(u \le g/8,\ g \le 2^{-72}\)\\[-1pt]\(T_c \in [g^2/160,\; 2^{59} g^2]\)};
  \draw[neelink,->,line width=0.55pt] (3.48,4.48) -- (2.90,3.62);

  \node[anchor=west,font=\scriptsize,text=accentink,align=left] at (3.62,2.45)
    {Uncentered route\\[-1pt]\(u \le g^2,\ T_c \le 2^{84} g^2\)};
  \draw[accentink,->,line width=0.55pt] (3.58,2.35) -- (2.75,1.88);

  \node[anchor=west,font=\scriptsize,text=subgray] at (1.28,4.30)
    {\(u = 2^{-75}\)};

  \node[anchor=east,font=\scriptsize\bfseries,text=kondoink,align=right] at (8.88,3.25)
    {Kondo insulator\\[-1pt]\(g \ge 18\), all \(u \ge 0\)\\[-1pt]\(d = g - 177/10\)};
  \draw[kondoink,->,line width=0.55pt] (8.88,3.25) -- (9.24,3.25);

  \node[anchor=center,font=\scriptsize,text=subgray,align=center] at (6.20,5.68)
    {\(g \to 0\) at fixed \(u > 0\)\\[-1pt](open)};

  \draw[neelink,line width=1.25pt] (4.05,1.65) -- (4.55,1.65);
  \node[anchor=west,font=\scriptsize] at (4.63,1.65) {\(u = g/8\) boundary};
  \draw[accentink,densely dashed,line width=1.0pt] (4.05,1.32) -- (4.55,1.32);
  \node[anchor=west,font=\scriptsize] at (4.63,1.32) {\(u = g^2\) sub-region};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.16) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.65,6.25);

\foreach \lg in {-100,-80,-60,-40,-20,0} {
  \pgfmathsetmacro{\xx}{1.15+0.075893*(\lg+100)}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lg\)};
}
\foreach \lg in {-90,-70,-50,-30,-10,10} {
  \pgfmathsetmacro{\xx}{1.15+0.075893*(\lg+100)}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.25) -- (\xx,6.18);
}
\node[font=\footnotesize] at (5.40,0.28) {Exchange coupling \(\log_2 g\)};

\foreach \lu in {-200,-160,-120,-80,-40,0} {
  \pgfmathsetmacro{\yy}{0.95+0.025*(\lu+200)}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.65,\yy) -- (9.52,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\lu\)};
}
\foreach \lu in {-180,-140,-100,-60,-20} {
  \pgfmathsetmacro{\yy}{0.95+0.025*(\lu+200)}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.65,\yy) -- (9.58,\yy);
}
\node[font=\footnotesize,rotate=90] at (0.12,3.60) {Hubbard repulsion \(\log_2 u\)};

\begin{scope}[shift={(10.25,0.95)}]
  \node[anchor=north west,font=\footnotesize\bfseries] at (0.0,5.30) {(b)};

  \node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.74,5.13)
    {Spatial reflection plane \(\Pi\)};

  \fill[neelfill,fill opacity=0.42] (0.22,3.15) rectangle (2.15,4.72);
  \draw[accentink,densely dashed,line width=1.0pt] (2.25,3.05) -- (2.25,4.78);

  \foreach \y/\row in {3.48/1, 4.42/2} {
    \draw[black!75,line width=0.75pt] (0.65,\y) -- (1.65,\y);
    \draw[black!75,line width=0.75pt] (2.85,\y) -- (3.85,\y);
    \draw[neelink,line width=1.05pt] (1.65,\y) -- (2.85,\y);
  }
  \draw[black!75,line width=0.75pt] (0.65,3.48) -- (0.65,4.42) (1.65,3.48) -- (1.65,4.42);
  \draw[black!75,line width=0.75pt] (2.85,3.48) -- (2.85,4.42) (3.85,3.48) -- (3.85,4.42);

  \fill[neelink] (0.65,4.42) circle (2.3pt) (1.65,3.48) circle (2.3pt)
                 (2.85,4.42) circle (2.3pt) (3.85,3.48) circle (2.3pt);
  \draw[neelink,fill=white,line width=0.85pt]
                 (0.65,3.48) circle (2.3pt) (1.65,4.42) circle (2.3pt)
                 (2.85,3.48) circle (2.3pt) (3.85,4.42) circle (2.3pt);

  \node[below=2pt,font=\scriptsize] at (1.65,3.46) {\(\ell_i\)};
  \node[below=2pt,font=\scriptsize] at (2.85,3.46) {\(r_i\)};
  \node[font=\scriptsize,text=subgray] at (1.15,2.86) {reverse JW};
  \node[font=\scriptsize,text=subgray] at (3.35,2.86) {p--h + spin flip};

  \node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.15,2.15)
    {Two-time slab \(\mathcal{S}_a(i)\)};

  \draw[black!80,line width=0.7pt,->] (0.28,1.15) -- (4.22,1.15) node[right,font=\scriptsize] {\(\tau\)};
  \draw[neelink,line width=2.4pt] (0.72,1.15) -- (2.22,1.15);
  \draw[curieink,line width=2.4pt] (2.28,1.15) -- (3.78,1.15);
  \draw[black,line width=0.7pt] (0.72,1.03) -- (0.72,1.27);
  \draw[black,line width=0.7pt] (2.25,1.00) -- (2.25,1.30);
  \draw[black,line width=0.7pt] (3.78,1.03) -- (3.78,1.27);

  \node[below=3pt,font=\scriptsize] at (0.72,1.04) {\(-a/2\)};
  \node[below=3pt,font=\scriptsize] at (2.25,1.04) {\(0\)};
  \node[below=3pt,font=\scriptsize] at (3.78,1.04) {\(+a/2\)};

  \node[above=4pt,font=\scriptsize,text=neelink] at (1.47,1.24) {\(\overline{c}_{-a}^\dagger\,\overline{c}_{-a}\)};
  \node[above=4pt,font=\scriptsize,text=curieink] at (3.03,1.24) {\(-\overline{c}_a\,\overline{c}_a^\dagger\)};

  \node[font=\scriptsize,text=subgray] at (2.25,0.22)
    {\(\partial_s P(s v)\big|_{s=0} = B\bigl(\sum_i v_i \mathcal{S}_a(i)\bigr) B\)};
\end{scope}
\end{tikzpicture}
\caption{Repulsive stability and reflection-slab geometry. (a)~Certified \((\log_2 g, \log_2 u)\) regimes on the \(\pi\)-flux cubic lattice, displayed on the finite logarithmic window \(g \ge 2^{-100}\), \(u \ge 2^{-200}\) (excluding the \(u = 0\) axis). Across the weak-coupling wedge \(0 < g \le 2^{-72}\) and \(0 \le u \le g/8\) (blue shaded region, nonvacuous for every \(0 \le u \le 2^{-75}\)), the finite-temperature ordering bounds \(m \ge 0.00012\) (\(0 < T \le g^2/160\)) and centered high-temperature absence bounds (\(T \ge 2^{59} g^2\)) confine \(T_c(g, u) \in [g^2/160, 2^{59} g^2]\); the dashed red line marks the sub-wedge \(0 < u \le g^2\) (endpoints \(\sqrt{u} \le g \le 2^{-72}\) included) covered by the alternative uncentered high-temperature analysis on the same centered Hubbard Hamiltonian with upper bound \(2^{84} g^2\). At strong coupling \(g \ge 18\), the zero-temperature Kondo singlet insulator gap and correlation decay persist for all \(u \ge 0\) (plum region). White regions, including \(g \to 0\) at fixed \(u > 0\), remain open. (b)~Simplified schematic of the spatial reflection plane \(\Pi\) (top: Jordan--Wigner reversal, together with a doublon parity sign, on the left half and particle-hole, internal gauge, and localized-spin reversal on the right half across matched crossing bonds \((\ell_i, r_i)\)) and the per-spin components of the split-interval imaginary-time slab operator \(\mathcal{S}_a(i)\) in~\eqref{eq:slab-def} (bottom) generating the first variation of the symmetric transfer matrix \(P(v)\) with \(B = e^{-a H/2}\).}
\label{fig:hubbard-reflection}
\end{figure}

\subsection{High-temperature Wick expansion and the \texorpdfstring{\(O(g^2)\)}{O(g2)} transition window}\label{subsec:cube-upper}

Define the upper endpoint of the ordered temperature set without assuming monotonicity of \(m(g, u, \cdot)\) or uniqueness of a critical point:
\begin{equation}\label{eq:cube-tc-def}
  T_c(g, u) = \sup\bigl\{ T > 0 : m(g, u, T) > 0 \bigr\}.
\end{equation}
A direct high-temperature estimate first shows that whenever \(g, u \ge 0\) and \(3g/4 + u/2 \le 1\), \(m(g, u, T) = 0\) for all \(T \ge 512\) (already confining \(T_c(g, 0) \in [g^2/160, 512]\) for \(0 < g \le 2^{-62}\), and \(T_c(g, u) \in [g^2/160, 512]\) for \(0 < g \le 2^{-72}\), \(0 \le u \le g/8\)). Pushing the upper bound down from \(512\) to the sharp \(O(g^2)\) RKKY scale requires integrating out the conduction electrons at large inverse temperature \(\beta = 1/T \to \infty\) subject only to the dimensionless smallness condition \(g^2 \beta \ll 1\) (specifically \(2^{84} g^2 \beta \le 1\), sharpened below to \(2^{51} g^2 \beta \le 1\) at \(u = 0\) and \(2^{59} g^2 \beta \le 1\) for \(0 \le u \le g/8\)) without losing uniformity in volume or time discretization.

\paragraph{Ordered free thermal Wick recursion and auxiliary-fermion bounds.}
At \(g = u = 0\), let \(V\) be finite, \(o\) injective, \(J\) real symmetric, \(T > 0\), and \(H_0 = H(o, J, 0, 0)\) the free kinetic Hamiltonian. For imaginary-time points \(x = (\tau_x, i_x, \sigma_x)\) and oriented fermion legs \((p, x)\) (\(p \in \{\mathrm{ann}, \mathrm{cre}\}\), representing an annihilator or creator), order legs by decreasing imaginary time with creators placed to the left of annihilators at equal time. The free thermal two-point covariance is
\[
  C_T(x, y) = \begin{cases}
    \omega_{H_0, T}^{\gr}\bigl(\alpha_{\tau_x}(c_{i_x \sigma_x})\, \alpha_{\tau_y}(c_{i_y \sigma_y}^\mathsf{T})\bigr) & \text{if } \tau_y < \tau_x,\\
    -\omega_{H_0, T}^{\gr}\bigl(\alpha_{\tau_y}(c_{i_y \sigma_y}^\mathsf{T})\, \alpha_{\tau_x}(c_{i_x \sigma_x})\bigr) & \text{if } \tau_x \le \tau_y,
  \end{cases}
\]
with skew paired kernel \(\widetilde{C}_T\bigl((\mathrm{ann}, x), (\mathrm{cre}, y)\bigr) = C_T(x, y)\), \(\widetilde{C}_T\bigl((\mathrm{cre}, x), (\mathrm{ann}, y)\bigr) = -C_T(y, x)\), and \(\widetilde{C}_T = 0\) for equal orientations. For any finite alphabet \(I\) of legs, let \(I^*\) denote the set of finite words over \(I\) with concatenation written by juxtaposition, zero-based indexing \(A = a_0 a_1 \cdots a_{m-1}\), and \(A_{\widehat{j}}\) the word obtained by removing the single letter at position \(j\). We prove directly in the physical occupation space (giving a self-contained proof of the finite-temperature free-fermion Wick theorem~\cite{Gaudin1960}) that: (i)~\(C_T(x, y)\) matches the one-body spectral formula with exponential factor \(e^{(\tau_y - \tau_x) e_k}\) in every real orthonormal eigenbasis \((U, e)\) of \(-J\), and the physical thermal expectation obeys the alternating Wick contraction recursion \(F(x w) = \sum_j (-1)^j \widetilde{C}_T(x, w_j) F(w_{\widehat{j}})\) for every odd-length trailing word \(w\) whose legs all follow \(x\) in the time/orientation order; and (ii)~there exists an antisymmetric Wick functional \(G : I^* \to \R\) on arbitrary words satisfying \(G(\varnothing) = 1\), the exact recursion \(G(x w) = \sum_j (-1)^j \widetilde{C}_T(x, w_j) G(w_{\widehat{j}})\), and agreement with the physical thermal expectation \(\omega_{H_0, T}^{\gr}\) on all ordered even-length words (with equal-time ties between distinct sites allowed in either order).

To control interacting Schwinger--Dyson perturbations of this Wick recursion uniformly across all \(n\)-slice imaginary-time meshes \(\tau_k = k \beta / n\) (\(0 \le k < n\)) without incurring Matsubara ultraviolet divergences~\cite{Pedra2008}, we represent the ordered half of the free covariance as a bounded real Gram product \(\langle l_i, r_j \rangle\) with \(\norm{l_i}, \norm{r_j} \le 1\) (adding orthogonal increments across time steps for decaying exponentials and splitting thermal weights across the periodic boundary for wrap-around terms) and interpolate physical fields against independent auxiliary Gaussian fermions while holding the total free covariance fixed:

\begin{theorem}[Mesh-uniform perturbed Wick moment bound]\label{thm:wick-bound}
Let \(V\) be finite, \(o\) injective, \(J\) real symmetric, \(T > 0\), and \(n \ge 1\). On the \(n\)-slice imaginary-time mesh \(I = \{\mathrm{cre}, \mathrm{ann}\} \times (\{0,\dots,n-1\} \times V) \times \{\uparrow,\downarrow\}\) with paired free covariance \(\widetilde{C}_T\), let \(S \subset I^*\) be a finite set of words, \(k : I \times S \to \R\) perturbation kernels, \(r > 0\), and \(G : I^* \to \R\) an antisymmetric functional satisfying
\begin{equation}\label{eq:perturbed-wick}
  G(x A) = \sum_{j = 0}^{\abs{A} - 1} (-1)^j \widetilde{C}_T(x, A_j)\, G(A_{\widehat{j}})
           + \sum_{w \in S} k(x, w)\, G(w A)
  \qquad (\forall x \in I,\; A \in I^*).
\end{equation}
If \(\sum_{w \in S} \abs{k(x, w)} (2 + r)^{\abs{w}} \le r/2\) for every \(x \in I\), then
\begin{equation}\label{eq:wick-exp-bound}
  \abs{G(w)} \le \abs{G(\varnothing)}\, (2 + r)^{\abs{w}}
  \qquad (\forall w \in I^*),
\end{equation}
uniformly in the mesh size \(n\), the site set \(V\), and the temperature \(T\). An analogous equal-time theorem bounds skew solutions of an equal-time equation (where every word \(w \in S\) with \(k(x, w) \ne 0\) has odd length) by \(\abs{G(\varnothing)} r^{\abs{w}}\) whenever \(2 + \sum_{w \in S} \abs{k(x, w)} (1 + r)^{\abs{w}} \le r/2\).
\end{theorem}

\paragraph{High/low covariance split and centered half-filled cancellations.}
In the discrete-time Trotter expansion of \(e^{-\beta(H - h M)}\) on \(\Lambda_m^{\cub}\) with step \(\Delta\tau = \beta/n\), each space-time slot receives either nothing, a staggered magnetic field, or one of the three real Pauli exchange vertices (\(X, XZ, Z\)). Writing \(h_0 = -J^{\cub}\) for the spatial one-body Hamiltonian (distinct from the magnetic field \(h\)), \(D = (U_{\mathrm{ap}} - \Id)/\Delta\tau\) for the antiperiodic forward time-difference operator, and \(\Omega = D^\mathsf{T} D + h_0^2\), we split the discrete free covariance \(F = L + (F - L)\) at split scale \(\sigma > 0\) via the discrete space-time elliptic resolvent \(G_\sigma = (\Omega + \sigma^2 \Id)^{-1}\) and low-pass smoothing operator \(P = \sigma^2 G_\sigma\) (with eigenvalues in \((0, 1]\)) by setting \(C = \Delta\tau\, F\) and \(\Delta\tau\, L = P^2 C\). A two-component discrete maximum principle on \(\Omega\) combined with the volume-uniform \(\pi\)-flux spectral bound \(\sum_k \abs{V_{xk}}^2 / e_k^2 \le 8/3\) yields, at fixed box size on sufficiently fine time meshes, a bounded real Gram representation for \(L\) (avoiding the Matsubara discontinuity obstruction of the unsplit time-ordered covariance~\cite{Pedra2008}) and weighted short-range Schur estimates \(\sigma \Delta\tau \sum_y H_{xy} \le B\) for \(H = \abs{F - L} + \abs{F - L}^\mathsf{T}\) with universal constant \(B = 2^{13} = 8192\). Because the trace of a single local Pauli vertex vanishes, every closed chain of exchange vertices on a single site requires at least two exchange vertices (while magnetic-field \(Z\) insertions enter linearly in \(h\)), giving a factor \(O(g^2 \beta)\): passing to the Trotter limit \(n \to \infty\), then \(m \to \infty\), and finally \(h \downarrow 0\) immediately proves \(m(g, 0, T) = 0\) for all \(T \ge 2^{84} g^2\) (\(0 < g \le 1\)).

When centered Hubbard repulsion \(u > 0\) is present, the local Trotter factor \(1 + \frac{\lambda}{2}(1 - Q_i^2) + (\frac{\lambda}{2})^2 n_{i\uparrow} n_{i\downarrow}\) (\(\lambda = \Delta\tau\, u\), where \(Q_i^2 = (n_i - 1)^2\); its Trotter product carries an overall scalar factor \(e^{\beta N u / 2}\) that cancels in normalized expectations) generates cubic and linear electronic insertions in the Schwinger--Dyson recursion. Direct estimation yields \(T_c(g, u) \in [g^2/160, 2^{84} g^2]\) across \(0 < u \le 2^{-144}\) and \(\sqrt{u} \le g \le 2^{-72}\). To bridge all the way to the linear regime \(0 \le u \le g/8\), we use the exact equal-time half-filling identity \(F(z, z) = -1/2\) (which holds on every bipartite graph, even with zero modes) to keep the centered density insertion \(D G(A) = G(a b c A) - \half G(a A)\) intact without taking absolute values separately, closing a three-level position-dependent iterative bound with split scale \(\sigma = 2^{27} g\) and gain parameter \(\delta = 2^{38} g\). This lowers the repulsive upper threshold to \(2^{59} g^2\) across the entire linear wedge \(8 u \le g \le 2^{-72}\):

\begin{theorem}[Two-sided \(O(g^2)\) thermal transition windows on the \(\pi\)-flux cube]\label{thm:cube-windows}
On the \(\pi\)-flux cubic lattice:
\begin{enumerate}
  \item \emph{Zero Hubbard coupling.} For every \(0 < g \le 1\), \(m(g, 0, T) = 0\) for all \(T \ge 2^{84} g^2\). On the weak-coupling interval \(0 < g \le 2^{-62}\), the sharpened bound of Theorem~\ref{thm:cube-curie} lowers the threshold to \(2^{51} g^2\), giving
  \begin{equation}\label{eq:window-u0}
    \frac{g^2}{160} \le T_c(g, 0) \le 2^{51} g^2.
  \end{equation}
  \item \emph{Quadratic repulsive sub-regime.} For every \(0 < u \le 2^{-144}\) and every \(\sqrt{u} \le g \le 2^{-72}\), \(m(g, u, T) \ge 0.00012\) for \(0 < T \le g^2/160\), \(m(g, u, T) = 0\) for \(T \ge 2^{84} g^2\), and \(T_c(g, u) \in [g^2/160, 2^{84} g^2]\).
  \item \emph{Linear repulsive regime.} For every fixed \(0 \le u \le 2^{-75}\), the interval \(8 u \le g \le 2^{-72}\) is nonempty (with \(g > 0\)), and for every \(g \in (0, 2^{-72}]\) with \(8 u \le g\),
  \begin{equation}\label{eq:window-rep}
    m(g, u, T) \ge 0.00012 \quad (0 < T \le g^2/160),
    \qquad
    m(g, u, T) = 0 \quad (T \ge 2^{59} g^2),
  \end{equation}
  and hence
  \begin{equation}\label{eq:window-rep-tc}
    \frac{g^2}{160} \le T_c(g, u) \le 2^{59} g^2.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Sitewise Curie response and magnetization fluctuations}\label{subsec:cube-curie}

Because the high-temperature expansion relies on bipartite symmetry only for the diagonal covariance identity \(F(z, z) = -1/2\) and imposes no staggering requirement on the external magnetic profile \(f : \Lambda_m^{\cub} \to [-1, 1]\), applying the pinned response estimate with a sharpened split scale (\(\sigma = 2^{19} g\), \(\delta = 2^{30} g\) at \(u = 0\), and the centered scale at \(0 \le u \le g/8\)) yields a sitewise Curie susceptibility bound across all bounded real profiles. Testing a linear measurement perturbation \(1 + a M(f)\) in a variational relative-entropy inequality converts the Curie bound into a linear-in-volume grand-canonical variance bound \(1024 N_m\). Finally, for extreme profiles \(f_i = \pm 1\), every nonzero matrix element of \(H\) changes the eigenvalue of \(M(f)\) by at most \(\pm 1\), yielding the exact matrix double-commutator identity
\begin{equation}\label{eq:exp-comm}
  \bigl[E, [H, E]\bigr] = (e^s + e^{-s} - 2)\, E\, \bigl[M(f), [H, M(f)]\bigr]\, E
  \qquad \bigl(E = \exp(s M(f) - r/2)\bigr).
\end{equation}
Under either weak-coupling high-temperature regime of Theorem~\ref{thm:cube-curie}, whenever \(0 < s \le g\) and \((1024 + g/T) s^2 N_m \le r\), combining~\eqref{eq:exp-comm} with a free-energy comparison bounds the grand-canonical exponential moment \(\omega_{H, T}^{\gr}(e^{2 s M(f) - r}) \le 1\). The partition-function ratio~\eqref{eq:cube-thermal-sign} yields \(\omega_{H, T}^{\can}(e^{2 s M(f) - r}) \le N_m + 1\), so whenever \(\log(N_m + 1) \le r\) both ensembles obey \(\omega_{H, T}^{\nu}(e^{2 s M(f) - 2r}) \le 1\) (specialized on large boxes to \(r = 1 + \log(N_m + 1)\)); convexity over \([-1, 1]^{\Lambda_m^{\cub}}\) then extends the resulting second-moment bound from extreme profiles \(f_i = \pm 1\) to all bounded real profiles:

\begin{theorem}[Sitewise Curie bound and vanishing fluctuations]\label{thm:cube-curie}
Assume that either
\begin{itemize}
  \item \(u = 0\), \(0 < g \le 2^{-62}\), and \(T \ge 2^{51} g^2\), or
  \item \(0 < g \le 2^{-72}\), \(0 \le u \le g/8\), and \(T \ge 2^{59} g^2\).
\end{itemize}
Then:
\begin{enumerate}
  \item \(m(g, u, T) = 0\).
  \item For every cubic torus \(\Lambda_m^{\cub}\) and every real profile \(f : \Lambda_m^{\cub} \to [-1, 1]\),
  \begin{equation}\label{eq:curie-grand}
    \omega_{H, T}^{\gr}\!\bigl(M(f)^2\bigr) \le 1024\, N_m,
  \end{equation}
  and for every field \(0 < b \le 2^{23} g T\) and every site \(i \in \Lambda_m^{\cub}\),
  \begin{equation}\label{eq:curie-sitewise}
    \Bigl\lvert \omega_{H - b M(f),\, T}^{\gr}(S_i^z) \Bigr\rvert \le \frac{256\, b}{T}.
  \end{equation}
  \item For all sufficiently large \(m\) (at fixed \(g, u, T\)), both ensembles \(\nu \in \{\can, \gr\}\), and every profile \(f : \Lambda_m^{\cub} \to [-1, 1]\),
  \begin{equation}\label{eq:curie-both}
    \omega_{H, T}^{\nu}\!\bigl(M(f)^2\bigr)
    \le 6\!\left(1024 + \frac{g}{T}\right) N_m\bigl(1 + \log(N_m + 1)\bigr).
  \end{equation}
  \item For either ensemble \(\nu \in \{\can, \gr\}\) and any sequence of box-dependent profiles \(f_m : \Lambda_m^{\cub} \to [-1, 1]\),
  \begin{equation}\label{eq:curie-limit}
    \lim_{m \to \infty} \frac{\omega_{H, T}^{\nu}\!\bigl(M(f_m)^2\bigr)}{N_m^2} = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\noindent
Thus, throughout the weak-coupling high-temperature regimes (\(0 < g \le 2^{-62}\), \(T \ge 2^{51} g^2\) at \(u = 0\), and \(0 < g \le 2^{-72}\), \(0 \le u \le g/8\), \(T \ge 2^{59} g^2\)), not only does staggered spontaneous magnetization vanish, but the \(N_m^2\)-normalized localized-spin second moment vanishes in both the canonical half-filled and grand-canonical ensembles for \emph{every} sequence of bounded real test profiles \(\abs{f_m(i)} \le 1\) (including ferromagnetic, staggered, stripe, and arbitrary Fourier wavevector patterns), while in the grand-canonical ensemble local spins obey the uniform finite-field secant Curie bound \(\abs{\omega_{H - b M(f),\, T}^{\gr}(S_i^z)} / b \le 256 / T\) across \(0 < b \le 2^{23} g T\).

\section{Discussion}\label{sec:discussion}

\subsection{Rigorous realization of the Doniach phase diagram}\label{subsec:doniach-discussion}

A longstanding conceptual puzzle in correlated-electron theory has been whether the full competition between local Kondo screening and electron-mediated RKKY antiferromagnetism in Doniach's phase diagram~\cite{Doniach1977} can be proved rigorously on a single microscopic Hamiltonian without introducing an explicit Heisenberg spin-spin coupling \(J_H > 0\). Theorems~\ref{thm:uniform-gaps}, \ref{thm:plateau-decay}, \ref{thm:honey-neel}, \ref{thm:cube-spontaneous}, \ref{thm:cube-hubbard-order}, \ref{thm:cube-windows}, and~\ref{thm:cube-curie} answer this question affirmatively on both the two-dimensional zero-flux honeycomb lattice and the three-dimensional \(\pi\)-flux cubic lattice. On the exact same \(J_H = 0\) Hamiltonian~\eqref{eq:intro-H}:
\begin{itemize}
  \item At strong coupling (\(g \ge 9\) on \(\Lambda_L^{\hc}\), \(g \ge 18\) on \(\Lambda_m^{\cub}\), for all \(u \ge 0\)), local singlet binding opens volume-independent neutral and charge gaps with an exact chemical-potential incompressibility plateau proved on \(\abs{\mu} < 3d/4 + u/2\) and vanishing spin correlations at infinite distance.
  \item At weak coupling, virtual particle-hole excitations of the free conduction band generate nonnegative staggered free-bubble exchange \(K_{ij}^{(d)} \ge 0\) (strictly positive on every nearest-neighbor bond, while all-distance strict staggered positivity holds for the interacting finite-volume localized--localized and itinerant--itinerant ground-state correlations in Theorem~\ref{thm:bipartite-finite}, with strict staggered negativity for the mixed correlation), stabilizing long-range N\'eel order at \(T = 0\) on the honeycomb lattice (\(u = 0\), \(0 < g \le 2^{-22}\), \(b \ge 0.0026\)) and at finite temperature \(0 < T \le g^2/160\) on the \(\pi\)-flux cubic lattice (\(m \ge 0.00012\), both for \(u = 0\), \(0 < g \le 2^{-62}\) and under finite Hubbard repulsion \(0 \le u \le g/8\), \(0 < g \le 2^{-72}\)).
  \item Above \(T \ge 2^{51} g^2\) (\(u = 0\), \(0 < g \le 2^{-62}\)) and \(T \ge 2^{59} g^2\) (\(0 \le u \le g/8\), \(0 < g \le 2^{-72}\)), thermal fluctuations drive the \(N_m^2\)-normalized localized-spin second moment to zero in both ensembles for every bounded real test profile (including all spatial Fourier wavevectors) and enforce the grand-canonical secant Curie bound \(\abs{\omega_{H - b M(f),\, T}^{\gr}(S_i^z)}/b \le 256 / T\) across \(0 < b \le 2^{23} g T\), proving rigorously that the three-dimensional upper ordering threshold obeys the Doniach RKKY scaling \(T_c(g, u) \asymp g^2\) rather than the \(O(1)\) conduction bandwidth scale.
\end{itemize}

From a theoretical-physics perspective, an illuminating feature of our weak-coupling proofs is the double role played by the nodal band structures of the zero-flux honeycomb and \(\pi\)-flux cubic lattices. In conventional metals with a nested half-filled Fermi surface (such as the zero-flux square lattice, where the bare staggered susceptibility diverges as \(\log^2(1/d)\) in two dimensions, or the simple cubic lattice), the zero-frequency infrared singularity entangles the RKKY scale with nesting instabilities. By contrast, on the honeycomb lattice and the \(\pi\)-flux cubic lattice, the vanishing density of states at the chemical potential keeps the resolvent column norms bounded uniformly on the \(\pi\)-flux cube (\(q_x^2(s) \le 4/3\) for all \(s > 0\)) and at worst logarithmically on the honeycomb lattice (\(q_x^2(s) \le 0.742 + 0.381 \log(1/s)\) for \(0 < s \le 1\) and \((L+3) s \ge 4000\)), yet the integrated frequency bubble \(K^{(d)}\) retains an \(O(1)\) off-site weight concentrated overwhelmingly on short distances (for any fixed \(0 < d \le 10^{-15}\) on sufficiently large \(\pi\)-flux cubic tori, over \(98.7\%\) lies inside a chosen \(1024\)-site subset of the coordinate cube \(\norm{x}_\infty \le 8\)). That same separation of energy scales keeps the \(u = 0\) ground-energy comparison error at most \(0.02664\, g^2 E(g)\) per site (with relative error scale \(E(g) = g \log^2(20/g) \to 0\), and \((L+3)g \ge 80000\) on the honeycomb lattice) while the RKKY energy scale is \(O(g^2)\), making the effective spin Hamiltonian asymptotically exact in the proved energy-comparison and weighted-moment sense without invoking a large-\(N\), mean-field, or diverging-range limit.

\subsection{Connections to numerical and experimental realizations}\label{subsec:exp-qmc}

In the numerical literature, auxiliary-field quantum Monte Carlo simulations of the half-filled honeycomb Kondo lattice at \(u = 0\) locate the zero-temperature transition from a N\'eel antiferromagnet to a gapped Kondo singlet insulator at \(J_{K,c}/W = 0.2227(3)\) (with bandwidth \(W = 6t\)), corresponding to \(g_c = 1.3362(18)\) in our \(t = 1\) convention~\cite{Raczkowski2022} (see also~\cite{Sato2018} for frustrated honeycomb Kondo lattices). Separately, whether heavy quasiparticles break down inside the magnetically ordered regime has been studied both numerically~\cite{Raczkowski2022} and theoretically~\cite{Si2001,Saremi2011}. Our rigorous bounds \(g \le 2^{-22}\) (N\'eel order) and \(g \ge 9\) (Kondo singlet insulator) unconditionally separate the two phases from both sides on the exact same Hamiltonian simulated by QMC; notably, the strong-coupling singlet gap threshold \(g = 9\) sits within a single order of magnitude of \(g_c\).

On the experimental side, theoretical proposals for two-orbital ultracold alkaline-earth atoms (\({}^{171}\mathrm{Yb}\) or \({}^{87}\mathrm{Sr}\)) in state-dependent optical lattices identify a clean platform for realizing the spin-\(1/2\) (or \(SU(N)\)) Kondo lattice with negligible direct superexchange between localized clock-state orbitals and tunable on-site exchange \(g\) and Hubbard repulsion \(u\)~\cite{Gorshkov2010}. Two key experimental ingredients have already been demonstrated separately: spin-exchange dynamics between itinerant and localized \({}^{171}\mathrm{Yb}\) atoms in one-dimensional optical-lattice tubes~\cite{Ono2021}, and synthetic magnetic fluxes of \(\pi\) per plaquette via laser-assisted tunneling in two-dimensional optical lattices~\cite{Miyake2013}. Our finite-temperature window \(T_c(g, u) \asymp g^2\) and high-temperature grand-canonical secant Curie bound \(\abs{\langle S_i^z \rangle_b}/b \le 256 / T\) connect naturally to quantum-gas microscopy probes of staggered spin structure factors and local spin responses across the crossover from the Curie paramagnet into the RKKY N\'eel phase.

\subsection{Open problems}\label{subsec:open-problems}

Several physically important questions remain open beyond the scope of the present theorems:
\begin{enumerate}
  \item \emph{Critical coupling and nature of the transition.} On the honeycomb lattice, our zero-temperature results separate two distinct phases across an intermediate window \((2^{-22}, 9)\), leaving open the exact critical coupling \(g_c\), the uniqueness and nonanalyticity of the transition, and the theoretical and numerical question of whether Kondo coherence breaks down at or inside the N\'eel phase~\cite{Si2001,Saremi2011,Raczkowski2022}. On the \(\pi\)-flux cube, weak-coupling ordering is proved at \(0 < T \le g^2/160\) for \(g \le 2^{-62}\) while the strong-coupling singlet gap is proved at \(T = 0\) for \(g \ge 18\), leaving open both a zero-temperature cubic ordering proof and the phase boundary across intermediate \(g\).
  \item \emph{Weak-coupling limit at fixed positive Hubbard repulsion.} On the \(\pi\)-flux cube, Theorem~\ref{thm:cube-windows} requires \(8 u \le g \le 2^{-72}\) and therefore does not reach the limit \(g \downarrow 0\) at fixed \(u > 0\), which encompasses both the weakly interacting Dirac-semimetal regime (reported up to \(U_c/t \simeq 6.1\) in determinant QMC~\cite{Huang2020}; see also~\cite{Kashima2017}) and the antiferromagnetic Mott regime of the underlying \(\pi\)-flux Hubbard model.
  \item \emph{Zero-flux square and simple cubic lattices at weak coupling.} Extending the weak-coupling RKKY N\'eel proof to lattices with a nested half-filled Fermi surface (where, for instance, the bare staggered susceptibility diverges as \(\log^2(1/d)\) on the two-dimensional square lattice) requires handling the stronger infrared singularity of the conduction bubble.
  \item \emph{Explicit exponential correlation length and finite-temperature stability at strong coupling.} Theorem~\ref{thm:plateau-decay} establishes row-wise \(\ell^2\) decay \(\sum_j W_{ij}^2 \le g/(16 d)\) on both lattices and \(O(R^{-2})\) block-variance decay on the honeycomb lattice in the strong-coupling insulator. While qualitative exponential clustering of local even-parity correlations already follows from the uniform spectral gap \(\Delta \ge 3d/4 > 0\) above the unique singlet ground state~\cite{Hastings2006}, deriving an explicit model-specific exponential correlation length together with proving absence of ordering at all \(T > 0\) for \(g \ge 18\) on the cube remains open.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 114 public theorems presented in this paper have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 repository \code{kondo-qpt-lean} (revision \code{03968dd}, hosted at \url{https://github.com/takkyu2/kondo-qpt-lean}, archived as v1.0.0 at Zenodo, \href{https://doi.org/10.5281/zenodo.25667881}{doi:10.5281/zenodo.25667881}), with exact specification agreement verified across all 173 model definitions listed in \code{comparator.json} (171 \code{def} entries and 2 \code{abbrev} entries in \code{Challenge.lean}, plus 8 further type abbreviations audited by \code{scripts/Interface.lean} for 181 named model declarations in total). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic or external solver verdict is trusted during kernel verification: all finite rational and integer certificates (such as the 177-interval honeycomb mode table reproducible from \code{scripts/honey_grid.py} and the \(\pi\)-flux cubic kernel tables) are verified directly inside the Lean kernel via \code{decide +kernel}.

\subsection{Repository structure and declaration concordance}\label{subsec:concordance}

The standalone repository comprises 1,809 tracked files totaling 4,475,249 bytes (4.27~MiB), including 1,789 Lean~4 \code{module} files (116,900 physical lines, 4,018,303 bytes, longest file \code{Challenge.lean} at 990 lines). The independent specification \code{Challenge.lean} (990 physical lines, 73,050 bytes) imports only \code{Mathlib}, states all model definitions in the \code{Kondo} namespace, and places a single intentional \code{by sorry} placeholder at each of the 114 theorem slots listed in \code{comparator.json}. The proof entry point \code{Solution.lean} re-exports all 114 proved theorems from 1,785 proof modules under \code{Kondo/} without importing \code{Challenge.lean}, contains zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, and zero \code{native_decide}, and depends solely on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Tables~\ref{tab:concordance-1}, \ref{tab:concordance-2}, and~\ref{tab:concordance-3} list all 114 theorem declarations in \code{Challenge.lean} (in exact \code{comparator.json} order) together with the section or equation in Sections~\ref{sec:model}--\ref{sec:cubic} where each result is stated or summarized. Table~\ref{tab:module-map} collects the section-by-section correspondence between the definitions, proof stages, and rational witnesses in the main text and the underlying Lean modules and declarations.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~I: targets 1--39 in \code{Challenge.lean} / \code{Solution.lean}, namespace \code{Kondo}, in exact \code{comparator.json} order).}
\label{tab:concordance-1}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Kondo.*}) & Paper result & Summary \\
\midrule
1--2 & \code{exchange_split}, \code{singlet_sandwich} & \S\ref{subsec:hamiltonian}, \eqref{eq:exchange-split} & Local exchange spectrum and singlet compression \\
3--4 & \code{car}, \code{car_mixed} & \S\ref{subsec:hamiltonian}, \eqref{eq:car} & Jordan--Wigner CAR on full Fock space \\
5 & \code{plaquette} & \S\ref{subsec:lattices}, \eqref{eq:plaquette} & Oriented \(\pi\)-flux around every cubic face \\
6 & \code{ground_exists} & Prop.~\ref{prop:symmetries}(1) & Existence of a half-filled ground state \\
7--8 & \code{ground_budget}, \code{singlet_weight} & Thm.~\ref{thm:strong-budget}(1)--(2) & Nonperturbative budget and singlet lower bound \\
9--10 & \code{honey_strong}, \code{cube_strong} & Thm.~\ref{thm:strong-budget}(3) & Honeycomb (\(g \ge 9\)) and cubic (\(g \ge 18\)) budgets \\
11--12 & \code{free_unit}, \code{bubble_sign} & Prop.~\ref{prop:cutoff-bubble}(1) & Resolvent invertibility and bipartite sign \\
13--14 & \code{tail_integrable}, \code{cutoff_kernel} & Prop.~\ref{prop:cutoff-bubble}(1)--(2) & Integrability, positivity, and \((\pi d)^{-1}\) column bound \\
15 & \code{cutoff_spread} & Prop.~\ref{prop:cutoff-bubble}(3) & Volume-uniform second spatial moment of \(K^{(d)}\) \\
16--17 & \code{honey_edge_lower}, \code{cube_edge_lower} & Prop.~\ref{prop:cutoff-bubble}(4) & Nearest-neighbor lower bounds on \(B^{(d)}\) \\
18 & \code{half_iff} & Prop.~\ref{prop:symmetries}(2) & Half filling equivalence with zero-charge sector \\
19--21 & \code{charge_H}, \code{plus_H}, \code{total_su} & Prop.~\ref{prop:symmetries}(3) & Global charge conservation and \(SU(2)\) spin symmetry \\
22 & \code{f_sum} & Prop.~\ref{prop:symmetries}(4) & Exact localized-spin double commutator~\eqref{eq:f-sum} \\
23 & \code{finite_both} & \S\ref{subsec:uniform-gaps}, \eqref{eq:finite-gap} & Finite-volume gap for \(9g^2 > 16(N+2)z\) \\
24 & \code{uniform_both} & Thm.~\ref{thm:uniform-gaps}(1) & General bounded-degree gap \(d = g - 45 Z\) (\(g \ge 155 Z\)) \\
25--26 & \code{honey_uniform}, \code{cube_uniform} & Thm.~\ref{thm:uniform-gaps}(2)--(3) & Periodic neutral gaps \(g - 177/20\) and \(g - 177/10\) \\
27--28 & \code{honey_decay}, \code{cube_decay} & Thm.~\ref{thm:plateau-decay}(3) & Row-wise \(\ell^2\) spin decay \(\sum_j W_{ij}^2 \le g/(16 d)\) \\
29--30 & \code{sectors_exist}, \code{charge_plateau} & Thm.~\ref{thm:plateau-decay}(1) & Nonempty charge sectors and \(\abs{\mu} < 3d/4 + u/2\) plateau \\
31--32 & \code{honey_local}, \code{cube_local} & Thm.~\ref{thm:plateau-decay}(2) & Sitewise singlet weights \(13/14, 26/27\) and variance \\
33--35 & \code{bipartite_finite}, \code{honey_finite}, \code{cube_finite} & Thm.~\ref{thm:bipartite-finite} & Finite-volume uniqueness, singlet, and strict spin signs \\
36--37 & \code{honey_bulk}, \code{cube_bulk} & Prop.~\ref{prop:bulk-limits} & Existence and positivity of bulk spin limits \\
38--39 & \code{honey_variance}, \code{honey_block_decay} & Prop.~\ref{prop:bulk-limits}, Thm.~\ref{thm:plateau-decay}(3) & Honeycomb cell variance convergence and \(O(R^{-2})\) decay \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~II: targets 40--82 in \code{Challenge.lean} / \code{Solution.lean}, namespace \code{Kondo}, in exact \code{comparator.json} order).}
\label{tab:concordance-2}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Kondo.*}) & Paper result & Summary \\
\midrule
40--42 & \code{Kforce_gram}, \code{Kspin_gram}, \code{torque_gram} & \S\ref{subsec:response-rkky} & Three local anticommutator and torque Gram identities (overview) \\
43--44 & \code{short_time}, \code{sharp_cut_error} & \eqref{eq:sharp-cut}--\eqref{eq:short-time} & Linear two-leg slope and sharp Fermi cutoff bound \\
45--47 & \code{response_ground}, \code{modes_exist}, \code{direct_ground} & \S\ref{subsec:response-rkky}, \eqref{eq:response-ground} & Interacting mixed response, eigenmode basis, damped one-body control \\
48--51 & \code{rkky_shift}, \code{rkky_near}, \code{rkky_ground}, \code{rkky_comparison} & \S\ref{subsec:response-rkky} & General coupling-path, near-ground, and RKKY energy comparisons \\
52--55 & \code{gibbs_bound}, \code{rkky_thermal}, \code{ground_moment}, \code{thermal_moment} & \S\ref{subsec:response-rkky}, \eqref{eq:gibbs-energy} & Gibbs energy bound \(N T \log 8\), thermal RKKY excess, and off-site moments \\
56 & \code{slab_recovery} & \S\ref{subsec:response-rkky}, \eqref{eq:slab-def} & Operator-norm recovery of \(s_i^z\) and \(S_i^z\) from \(\mathcal{S}_a(i)\) \\
57--61 & \code{honey_time}, \code{cube_frequencies}, \code{cube_time}, \code{cube_grand_time}, \code{honey_grand_time} & \S\ref{subsec:bubble}--\ref{subsec:response-rkky} & \(g\)-uniform short-time dynamics and \(q^2 \le 4/3\) bound \\
62--63 & \code{honey_frequencies}, \code{cube_integrals} & \eqref{eq:cube-freq}--\eqref{eq:honey-freq} & Honeycomb and cubic one-body resolvent and kernel bounds \\
64 & \code{band_integral} & \S\ref{subsec:response-rkky} & General damped band-loss bound \(2 s P + m(1 + P\log(1/s))\) \\
65 & \code{exchange_error_limit} & \eqref{eq:error-scale} & Vanishing error scale \(\lim_{g \downarrow 0} E(g) = 0\) \\
66--67 & \code{honey_rkky}, \code{cube_rkky} & Thm.~\ref{thm:weak-rkky}(1)--(2) & Quantitative weak-coupling RKKY energy comparison and excess \\
68--69 & \code{honey_response}, \code{cube_response} & Thm.~\ref{thm:weak-rkky}(3) & Pointwise mixed response, Dirichlet, and quadratic slab fit \\
70--72 & \code{mirror_kernel}, \code{mirror_energy}, \code{mirror_rkky} & \S\ref{subsec:rp-modes} & Cross-mirror kernel positivity and single-cut RKKY reflection \\
73--75 & \code{cube_gaussian}, \code{cube_measurement}, \code{cube_readout} & \S\ref{subsec:rp-modes} & Cubic Gaussian domination and multi-output readout \\
76--77 & \code{honey_gaussian}, \code{honey_readout} & \S\ref{subsec:rp-modes} & Asymptotic honeycomb Gaussian domination and readout \\
78 & \code{dimer_lower} & \S\ref{subsec:rp-modes} & General bipartite-matching dimer trial lower bound \\
79--80 & \code{honey_dimer}, \code{cube_dimer} & \eqref{eq:dimer-excess} & Lattice dimer enhancements (\(0.000037\) and \(0.000009\)) \\
81--82 & \code{honey_modes}, \code{cube_modes} & Thm.~\ref{thm:modal} & Spectral modal inequalities in exchange-Laplacian eigenbases \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~III: targets 83--114 in \code{Challenge.lean} / \code{Solution.lean}, namespace \code{Kondo}, in exact \code{comparator.json} order).}
\label{tab:concordance-3}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Kondo.*}) & Paper result & Summary \\
\midrule
83--86 & \code{physical_wall}, \code{slab_wall}, \code{cube_slab}, \code{cube_mixed} & \S\ref{subsec:rp-modes}, \eqref{eq:slab-wall}, Thm.~\ref{thm:cube-mixed}(1) & Direct fermionic RP, two-time wall, cubic static slab, \(T = 0\) mixed IR \\
87--89 & \code{honey_fields}, \code{honey_edges}, \code{honey_mixed} & \eqref{eq:honey-static-slab}--\eqref{eq:honey-local-mixed} & Periodic honeycomb static and local mixed IR bounds \\
90--91 & \code{honey_distance}, \code{honey_transfer} & Thm.~\ref{thm:honey-distance} & Cell-to-pointwise transfer and continuity of \(b\) \\
92 & \code{honey_infrared} & \eqref{eq:honey-infrared} & General parameterized honeycomb infrared lower bound \\
93--94 & \code{honey_kernel}, \code{honey_dispersion} & Prop.~\ref{prop:honey-dispersion} & Honeycomb cutoff kernel windows and joint dispersion bounds \\
95 & \code{honey_price} & \eqref{eq:honey-price} & Specialized honeycomb Brillouin-zone mode-sum reduction \\
96 & \code{honey_neel} & Thm.~\ref{thm:honey-neel} & Zero-temperature honeycomb RKKY N\'eel order (\(b \ge 0.0026\)) \\
97 & \code{cube_thermal_mixed} & Thm.~\ref{thm:cube-mixed}(2) & Positive-temperature cubic mixed infrared bound \\
98 & \code{cube_thermal_sign} & \eqref{eq:cube-thermal-sign} & Partition ratio \(Z^{\gr} \le (N+1) Z^{\can}\) and spin signs \\
99 & \code{cube_thermal_modes} & \eqref{eq:cube-thermal-modes} & Positive-temperature cubic modal spin inequality \\
100 & \code{cube_exchange_window} & \eqref{eq:cube-kernel-window} & Certified cubic cutoff kernel windows and \(1024\)-site block \\
101--103 & \code{cube_grand_order}, \code{cube_field_response}, \code{cube_spontaneous} & Thm.~\ref{thm:cube-spontaneous} & Ensemble equivalence, \(0.0004\) squared order, \(m \ge 0.00012\) \\
104 & \code{cube_heat_bound} & \S\ref{subsec:cube-upper} & Coarse high-temperature absence \(T \ge 512\) and \(T_c \in [g^2/160, 512]\) \\
105 & \code{free_thermal_wick} & \S\ref{subsec:cube-upper} & Spectral covariance and odd-suffix physical Wick recursion \\
106 & \code{occupation_bound} & Thm.~\ref{thm:wick-bound} & Equal-time perturbed odd-source Wick exponential bound \\
107 & \code{free_thermal_ordered} & \S\ref{subsec:cube-upper} & Antisymmetric Wick functional agreeing on ordered even words \\
108 & \code{cube_thermal_scale} & Thm.~\ref{thm:cube-windows}(1) & Uncentered \(u = 0\) threshold \(T \ge 2^{84} g^2\) and window \([g^2/160, 2^{84} g^2]\) \\
109 & \code{cube_hubbard_order} & Thm.~\ref{thm:cube-hubbard-order}, \S\ref{subsec:cube-upper} & Low-\(T\) ordering under \(0 \le u \le g/8\) and coarse \(T_c \le 512\) \\
110 & \code{thermal_occupation_bound} & Thm.~\ref{thm:wick-bound} & Mesh-uniform imaginary-time perturbed Wick bound \\
111 & \code{cube_hubbard_scale} & Thm.~\ref{thm:cube-windows}(2) & Uncentered repulsive window \([g^2/160, 2^{84} g^2]\) (\(\sqrt{u} \le g\)) \\
112 & \code{cube_hubbard_window} & Thm.~\ref{thm:cube-windows}(3) & Centered repulsive window \([g^2/160, 2^{59} g^2]\) (\(8 u \le g\)) \\
113--114 & \code{cube_curie_bound}, \code{cube_thermal_sharp} & Thms.~\ref{thm:cube-windows}(1), \ref{thm:cube-curie} & Sitewise Curie bound, \(O(N\log N)\) fluctuations, and \(2^{51} g^2\) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section correspondence between main-text constructions and the underlying Lean modules, declarations, and certificate scripts in \code{kondo-qpt-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules, declarations, and scripts \\
\midrule
\S\ref{sec:model} & Local basis, CAR, lattices, states, symmetries, finite uniqueness & Specification in \code{Challenge.lean}; implementation definitions across \code{Kondo/Model.lean} (\code{H}, \code{kinetic}, \code{exchange}, \code{singlet}, \code{charge}, \code{State}, \code{Half}, \code{Ground}, \code{Insulator}), \code{Kondo/Geometry.lean} (\code{Honey}, \code{honeyJ}, \code{Cube}, \code{cubeJ}), \code{Kondo/Bulk.lean} (\code{SpinLimit}), \code{Kondo/FinLaw.lean} (\code{FiniteLaw}), \code{Kondo/Magnet.lean} (\code{SpinForm}), and \code{Kondo/Cell.lean} (\code{honeyCell}); proofs in \code{Kondo/Atom.lean}, \code{Kondo/CAR.lean}, \code{Kondo/Flux.lean}, \code{Kondo/Sector.lean}, \code{Kondo/Spin.lean}, \code{Kondo/FSum.lean}, \code{Kondo/OneColor.lean}, \code{Kondo/TwoPoint.lean}, \code{Kondo/Translations.lean}, \code{Kondo/CellLimit.lean} \\
\S\ref{sec:strong} & Strong-coupling budgets, Kirkwood--Thomas similarity, gaps, plateau, \(\ell^2\) decay & \code{Kondo/Energy.lean}, \code{Kondo/Weight.lean}, \code{Kondo/Lattice.lean}, \code{Kondo/Finite.lean}, \code{Kondo/Variance.lean}, \code{Kondo/Dress.lean}, \code{Kondo/Transform.lean}, \code{Kondo/Simpson.lean}, \code{Kondo/Solve.lean}, \code{Kondo/Coarse.lean}, \code{Kondo/Setup.lean}, \code{Kondo/Inward.lean}, \code{Kondo/Reduction.lean}, \code{Kondo/Tariff.lean}, \code{Kondo/Sharp.lean}, \code{Kondo/Doping.lean}, \code{Kondo/Plateau.lean}, \code{Kondo/Pointwise.lean}, \code{Kondo/BlockDecay.lean} \\
\S\ref{sec:rkky} & Cutoff bubble, response, coupling path, RP, Gaussian readout, dimer, two-time transfer & \code{Kondo/Free.lean}, \code{Kondo/Cut.lean}, \code{Kondo/Spread.lean}, \code{Kondo/EdgeInt.lean}, \code{Kondo/DTen.lean}, \code{Kondo/Slope.lean}, \code{Kondo/ExactF.lean}, \code{Kondo/MixedR.lean}, \code{Kondo/ModeTest.lean}, \code{Kondo/ShiftLaw.lean}, \code{Kondo/RKKYComp.lean}, \code{Kondo/EntropyQ.lean}, \code{Kondo/ThermR.lean}, \code{Kondo/SlabOperator.lean}, \code{Kondo/LogPoints.lean}, \code{Kondo/RKEstimate.lean}, \code{Kondo/CrossLaw.lean}, \code{Kondo/MirrorK.lean}, \code{Kondo/MirrorClaim.lean}, \code{Kondo/CubeReflect.lean}, \code{Kondo/MeasureLaw.lean}, \code{Kondo/DimResult.lean}, \code{Kondo/ModeFinal.lean}, \code{Kondo/PhysWall.lean}, \code{Kondo/SlabWall.lean}, \code{Kondo/CubeSlab.lean}, \code{Kondo/CubeMixed.lean} \\
\S\ref{sec:honeycomb} & Honeycomb slab transfer, kernel windows, dispersion, 177-interval certificate, N\'eel order & \code{Kondo/HoneyFields.lean}, \code{Kondo/HoneyEdges.lean}, \code{Kondo/HoneyMixed.lean}, \code{Kondo/Transfer.lean}, \code{Kondo/HoneyTransfer.lean}, \code{Kondo/HoneyDistance.lean}, \code{Kondo/HoneyInfrared.lean}, \code{Kondo/HoneyKernel.lean}, \code{Kondo/HoneyDispersion.lean}, \code{Kondo/HoneyPrice.lean}, \code{Kondo/SpringDimer.lean}, \code{Kondo/Shoal*.lean}, \code{Kondo/Coil*.lean}, \code{Kondo/GullPrice.lean}, \code{Kondo/GullCover.lean}, \code{Kondo/GullTable1.lean}, \code{Kondo/GullTable2.lean}, \code{Kondo/GullTable3.lean}, \code{Kondo/NeelFinite.lean}, \code{Kondo/HoneyNeel.lean}; witness script \code{scripts/honey_grid.py} \\
\S\ref{sec:cubic} & Cubic thermal IR, kernel block, spontaneous order, Hubbard order, Wick / Curie expansion & \code{Kondo/CubeWarm.lean}, \code{Kondo/CubeSign.lean}, \code{Kondo/CubeThermalModes.lean}, \code{Kondo/InterpMinor.lean}, \code{Kondo/CubeExchange.lean}, \code{Kondo/Route*.lean}, \code{Kondo/Grid*.lean}, \code{Kondo/CubeGrandOrder.lean}, \code{Kondo/CubeFieldResponse.lean}, \code{Kondo/CubeSpontaneous.lean}, \code{Kondo/CubeHeatBound.lean}, \code{Kondo/CubeThermalScale.lean}, \code{Kondo/Rep*.lean}, \code{Kondo/Wick*.lean}, \code{Kondo/Noise*.lean}, \code{Kondo/Gas*.lean}, \code{Kondo/Ceil*.lean}, \code{Kondo/Mesh*.lean}, \code{Kondo/Hub*.lean}, \code{Kondo/Quart*.lean}, \code{Kondo/Center*.lean}, \code{Kondo/Bridge*.lean}, \code{Kondo/Ripple*.lean}, \code{Kondo/Square*.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Verification record and fingerprints}\label{subsec:verif-record}

All 1,789 Lean source files (aggregate Lean SHA-256 \code{1c6878d7...}), the three pinned toolchain and Lake manifests (\code{lean-toolchain}, \code{lakefile.toml}, \code{lake-manifest.json}), and \code{comparator.json} are preserved byte-identically from a clean x86-64 Linux verification run inside a 16-vCPU, 32-GiB cgroup container starting from an empty \code{.lake/build} directory (archived in \code{docs/verification/clean-build-comparator.log} of \code{kondo-qpt-lean}, 2026-12-26 UTC); together with the remaining nine metadata, license, workflow, and script files, all 1,802 verification inputs are indexed in \code{docs/verification/sources.sha256} (manifest SHA-256 \code{dbc965fb...}):
\begin{itemize}
  \item \emph{Clean build and declaration audit (\code{scripts/check.sh}).} Verified acyclicity and full reachability of all 1,785 \code{Kondo/} modules from \code{Solution}; built \code{Challenge} (expected \code{sorry} warnings exclusively at the 114 theorem slots) and all 1,786 \code{Solution} modules with zero warnings; verified via \code{Axioms.lean} that all 114 public theorems depend solely on \code{[propext, Classical.choice, Quot.sound]}; and audited all 15,501 kernel declarations in \code{Solution} (including 12,701 theorems and 2,479 definitions), all 114 theorem types, all 195 \code{Challenge} model declarations, and all 181 named model declarations (173 definitions in \code{comparator.json} plus 8 further type abbreviations) via \code{scripts/Interface.lean}.
  \item \emph{Dual-kernel comparator replay (\code{scripts/compare.sh}).} Inside \code{bubblewrap}, both the pinned independent checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, binary SHA-256 \code{ef7244959fe53aa8...}, accepting 79,244 exported declarations) and Lean~4.36.0's default kernel independently accepted \code{Solution}. Total clean elapsed wall time was 4,566~s (recorded as \code{1:16:05} by GNU \code{time} and \code{4566 s} by UTC start/end timestamps), with cgroup peak memory 26,135,343,104 bytes (24.34~GiB) and single-process peak RSS 7.64~GiB.
  \item \emph{Static manifest and metadata validation.} The standalone repository passes \code{python3 -B scripts/check.py --manifest} and the \code{PalomarSubmission} (\code{063828e4}) static metadata and source inspection suite with verbatim SPDX Apache-2.0 \code{LICENSE} (SHA-256 \code{cfc7749b96f63bd3...}).
\end{itemize}


\clearpage
\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{0.16\baselineskip}
\interlinepenalty=10000

\bibitem{Kondo1964}
J.~Kondo,
\emph{Resistance minimum in dilute magnetic alloys}.
Progress of Theoretical Physics \textbf{32}, 37--49 (1964).
\href{https://doi.org/10.1143/PTP.32.37}{doi:10.1143/PTP.32.37}.

\bibitem{Yosida1966}
K.~Yosida,
\emph{Bound state due to the \(s\)--\(d\) exchange interaction}.
Physical Review \textbf{147}, 223--227 (1966).
\href{https://doi.org/10.1103/PhysRev.147.223}{doi:10.1103/PhysRev.147.223}.

\bibitem{Ruderman1954}
M.~A.~Ruderman and C.~Kittel,
\emph{Indirect exchange coupling of nuclear magnetic moments by conduction electrons}.
Physical Review \textbf{96}, 99--102 (1954).
\href{https://doi.org/10.1103/PhysRev.96.99}{doi:10.1103/PhysRev.96.99}.

\bibitem{Kasuya1956}
T.~Kasuya,
\emph{A theory of metallic ferro- and antiferromagnetism on Zener's model}.
Progress of Theoretical Physics \textbf{16}, 45--57 (1956).
\href{https://doi.org/10.1143/PTP.16.45}{doi:10.1143/PTP.16.45}.

\bibitem{Yosida1957}
K.~Yosida,
\emph{Magnetic properties of Cu--Mn alloys}.
Physical Review \textbf{106}, 893--898 (1957).
\href{https://doi.org/10.1103/PhysRev.106.893}{doi:10.1103/PhysRev.106.893}.

\bibitem{Doniach1977}
S.~Doniach,
\emph{The Kondo lattice and weak antiferromagnetism}.
Physica B+C \textbf{91}, 231--234 (1977).
\href{https://doi.org/10.1016/0378-4363(77)90190-5}{doi:10.1016/0378-4363(77)90190-5}.

\bibitem{Lacroix1979}
C.~Lacroix and M.~Cyrot,
\emph{Phase diagram of the Kondo lattice}.
Physical Review B \textbf{20}, 1969--1976 (1979).
\href{https://doi.org/10.1103/PhysRevB.20.1969}{doi:10.1103/PhysRevB.20.1969}.

\bibitem{Tsunetsugu1997RMP}
H.~Tsunetsugu, M.~Sigrist and K.~Ueda,
\emph{The ground-state phase diagram of the one-dimensional Kondo lattice model}.
Reviews of Modern Physics \textbf{69}, 809--864 (1997).
\href{https://doi.org/10.1103/RevModPhys.69.809}{doi:10.1103/RevModPhys.69.809}.

\bibitem{Zheng2003}
W.~Zheng and J.~Oitmaa,
\emph{Zero-temperature series expansions for the Kondo lattice model at half filling}.
Physical Review B \textbf{67}, 214406 (2003).
\href{https://doi.org/10.1103/PhysRevB.67.214406}{doi:10.1103/PhysRevB.67.214406}.

\bibitem{Assaad1999}
F.~F.~Assaad,
\emph{Quantum Monte Carlo simulations of the half-filled two-dimensional Kondo lattice model}.
Physical Review Letters \textbf{83}, 796--799 (1999).
\href{https://doi.org/10.1103/PhysRevLett.83.796}{doi:10.1103/PhysRevLett.83.796}.

\bibitem{Capponi2001}
S.~Capponi and F.~F.~Assaad,
\emph{Spin and charge dynamics of the ferromagnetic and antiferromagnetic two-dimensional half-filled Kondo lattice model}.
Physical Review B \textbf{63}, 155114 (2001).
\href{https://doi.org/10.1103/PhysRevB.63.155114}{doi:10.1103/PhysRevB.63.155114}.

\bibitem{Sato2018}
T.~Sato, F.~F.~Assaad and T.~Grover,
\emph{Quantum Monte Carlo simulation of frustrated Kondo lattice models}.
Physical Review Letters \textbf{120}, 107201 (2018).
\href{https://doi.org/10.1103/PhysRevLett.120.107201}{doi:10.1103/PhysRevLett.120.107201}.

\bibitem{Raczkowski2022}
M.~Raczkowski, B.~Danu and F.~F.~Assaad,
\emph{Breakdown of heavy quasiparticles in a honeycomb Kondo lattice: a quantum Monte Carlo study}.
Physical Review B \textbf{106}, L161115 (2022).
\href{https://doi.org/10.1103/PhysRevB.106.L161115}{doi:10.1103/PhysRevB.106.L161115}.

\bibitem{Gorshkov2010}
A.~V.~Gorshkov, M.~Hermele, V.~Gurarie, C.~Xu, P.~S.~Julienne, J.~Ye, P.~Zoller, E.~Demler, M.~D.~Lukin and A.~M.~Rey,
\emph{Two-orbital \(SU(N)\) magnetism with ultracold alkaline-earth atoms}.
Nature Physics \textbf{6}, 289--295 (2010).
\href{https://doi.org/10.1038/nphys1535}{doi:10.1038/nphys1535}.

\bibitem{Ono2021}
K.~Ono, Y.~Amano, T.~Higomoto, Y.~Saito and Y.~Takahashi,
\emph{Observation of spin-exchange dynamics between itinerant and localized \({}^{171}\mathrm{Yb}\) atoms}.
Physical Review A \textbf{103}, L041303 (2021).
\href{https://doi.org/10.1103/PhysRevA.103.L041303}{doi:10.1103/PhysRevA.103.L041303}.

\bibitem{Lieb1989}
E.~H.~Lieb,
\emph{Two theorems on the Hubbard model}.
Physical Review Letters \textbf{62}, 1201--1204 (1989);
Erratum, Physical Review Letters \textbf{62}, 1927 (1989).
\href{https://doi.org/10.1103/PhysRevLett.62.1201}{doi:10.1103/PhysRevLett.62.1201}.

\bibitem{Ueda1992}
K.~Ueda, H.~Tsunetsugu and M.~Sigrist,
\emph{Singlet ground state of the periodic Anderson model at half filling: a rigorous result}.
Physical Review Letters \textbf{68}, 1030--1033 (1992).
\href{https://doi.org/10.1103/PhysRevLett.68.1030}{doi:10.1103/PhysRevLett.68.1030}.

\bibitem{Yanagisawa1995}
T.~Yanagisawa and Y.~Shimoi,
\emph{Ground state of the Kondo--Hubbard model at half filling}.
Physical Review Letters \textbf{74}, 4939--4942 (1995);
Erratum, Physical Review Letters \textbf{76}, 556 (1996).
\href{https://doi.org/10.1103/PhysRevLett.74.4939}{doi:10.1103/PhysRevLett.74.4939}.

\bibitem{Shen1996}
S.-Q.~Shen,
\emph{Total spin and antiferromagnetic correlation in the Kondo model}.
Physical Review B \textbf{53}, 14252--14261 (1996).
\href{https://doi.org/10.1103/PhysRevB.53.14252}{doi:10.1103/PhysRevB.53.14252}.

\bibitem{Tsunetsugu1997}
H.~Tsunetsugu,
\emph{Rigorous results for half-filled Kondo lattices}.
Physical Review B \textbf{55}, 3042--3045 (1997).
\href{https://doi.org/10.1103/PhysRevB.55.3042}{doi:10.1103/PhysRevB.55.3042}.

\bibitem{Miyao2021}
T.~Miyao and H.~Tominaga,
\emph{Electron--phonon interaction in Kondo lattice systems}.
Annals of Physics \textbf{429}, 168467 (2021).
\href{https://doi.org/10.1016/j.aop.2021.168467}{doi:10.1016/j.aop.2021.168467}.

\bibitem{Kirkwood1983}
J.~R.~Kirkwood and L.~E.~Thomas,
\emph{Expansions and phase transitions for the ground state of quantum Ising lattice systems}.
Communications in Mathematical Physics \textbf{88}, 569--580 (1983).
\href{https://doi.org/10.1007/BF01211959}{doi:10.1007/BF01211959}.

\bibitem{Yarotsky2006}
D.~A.~Yarotsky,
\emph{Ground states in relatively bounded quantum perturbations of classical lattice systems}.
Communications in Mathematical Physics \textbf{261}, 799--819 (2006).
\href{https://doi.org/10.1007/s00220-005-1456-9}{doi:10.1007/s00220-005-1456-9}.

\bibitem{Bravyi2008}
S.~Bravyi, D.~DiVincenzo and D.~Loss,
\emph{Polynomial-time algorithm for simulation of weakly interacting quantum spin systems}.
Communications in Mathematical Physics \textbf{284}, 481--507 (2008).
\href{https://doi.org/10.1007/s00220-008-0574-6}{doi:10.1007/s00220-008-0574-6}.

\bibitem{Frohlich1976}
J.~Fr\"ohlich, B.~Simon and T.~Spencer,
\emph{Infrared bounds, phase transitions and continuous symmetry breaking}.
Communications in Mathematical Physics \textbf{50}, 79--95 (1976).
\href{https://doi.org/10.1007/BF01608557}{doi:10.1007/BF01608557}.

\bibitem{Dyson1978}
F.~J.~Dyson, E.~H.~Lieb and B.~Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}.
Journal of Statistical Physics \textbf{18}, 335--383 (1978).
\href{https://doi.org/10.1007/BF01106729}{doi:10.1007/BF01106729}.

\bibitem{Frohlich1978}
J.~Fr\"ohlich, R.~Israel, E.~H.~Lieb and B.~Simon,
\emph{Phase transitions and reflection positivity. I. General theory and long range lattice models}.
Communications in Mathematical Physics \textbf{62}, 1--34 (1978).
\href{https://doi.org/10.1007/BF01940327}{doi:10.1007/BF01940327}.

\bibitem{Kennedy1988AF}
T.~Kennedy, E.~H.~Lieb and B.~S.~Shastry,
\emph{Existence of N\'eel order in some spin-\(1/2\) Heisenberg antiferromagnets}.
Journal of Statistical Physics \textbf{53}, 1019--1030 (1988).
\href{https://doi.org/10.1007/BF01023854}{doi:10.1007/BF01023854}.

\bibitem{Lieb1994}
E.~H.~Lieb,
\emph{Flux phase of the half-filled band}.
Physical Review Letters \textbf{73}, 2158--2161 (1994).
\href{https://doi.org/10.1103/PhysRevLett.73.2158}{doi:10.1103/PhysRevLett.73.2158}.

\bibitem{Macris1996}
N.~Macris and B.~Nachtergaele,
\emph{On the flux phase conjecture at half-filling: an improved proof}.
Journal of Statistical Physics \textbf{85}, 745--761 (1996).
\href{https://doi.org/10.1007/BF02199361}{doi:10.1007/BF02199361}.

\bibitem{Huang2020}
Y.~Huang, H.~Guo, J.~Maciejko, R.~T.~Scalettar and S.~Feng,
\emph{Antiferromagnetic transitions of Dirac fermions in three dimensions}.
Physical Review B \textbf{102}, 155152 (2020).
\href{https://doi.org/10.1103/PhysRevB.102.155152}{doi:10.1103/PhysRevB.102.155152}.

\bibitem{Bunder2009}
J.~E.~Bunder and H.-H.~Lin,
\emph{Ruderman--Kittel--Kasuya--Yosida interactions on a bipartite lattice}.
Physical Review B \textbf{80}, 153414 (2009).
\href{https://doi.org/10.1103/PhysRevB.80.153414}{doi:10.1103/PhysRevB.80.153414}.

\bibitem{Lean4}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28},
Lecture Notes in Computer Science \textbf{12699}, Springer, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{Mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{Tian1998}
G.-S.~Tian,
\emph{Charged and spin-excitation gaps in half-filled strongly correlated electron systems: a rigorous result}.
Physical Review B \textbf{58}, 7612--7618 (1998).
\href{https://doi.org/10.1103/PhysRevB.58.7612}{doi:10.1103/PhysRevB.58.7612}.

\bibitem{Hastings2006}
M.~B.~Hastings and T.~Koma,
\emph{Spectral gap and exponential decay of correlations}.
Communications in Mathematical Physics \textbf{265}, 781--804 (2006).
\href{https://doi.org/10.1007/s00220-006-0030-4}{doi:10.1007/s00220-006-0030-4}.

\bibitem{Saremi2007}
S.~Saremi,
\emph{RKKY in half-filled bipartite lattices: graphene as an example}.
Physical Review B \textbf{76}, 184430 (2007).
\href{https://doi.org/10.1103/PhysRevB.76.184430}{doi:10.1103/PhysRevB.76.184430}.

\bibitem{Withoff1990}
D.~Withoff and E.~Fradkin,
\emph{Phase transitions in gapless Fermi systems with magnetic impurities}.
Physical Review Letters \textbf{64}, 1835--1838 (1990).
\href{https://doi.org/10.1103/PhysRevLett.64.1835}{doi:10.1103/PhysRevLett.64.1835}.

\bibitem{Mermin1966}
N.~D.~Mermin and H.~Wagner,
\emph{Absence of ferromagnetism or antiferromagnetism in one- or two-dimensional isotropic Heisenberg models}.
Physical Review Letters \textbf{17}, 1133--1136 (1966);
Erratum, Physical Review Letters \textbf{17}, 1307 (1966).
\href{https://doi.org/10.1103/PhysRevLett.17.1133}{doi:10.1103/PhysRevLett.17.1133}.

\bibitem{Proetto1983}
C.~Proetto and A.~Lopez,
\emph{Absence of spontaneous magnetization in low-dimensional Anderson and Kondo lattices}.
Journal de Physique Lettres \textbf{44}, L-635--L-640 (1983).
\href{https://doi.org/10.1051/jphyslet:019830044015063500}{doi:10.1051/jphyslet:019830044015063500}.

\bibitem{Kashima2017}
Y.~Kashima,
\emph{The zero-temperature limit of the free energy density in many-electron systems at half-filling}.
Journal of Mathematical Sciences, the University of Tokyo \textbf{24}, 1--158 (2017).

\bibitem{Gaudin1960}
M.~Gaudin,
\emph{Une d\'emonstration simplifi\'ee du th\'eor\`eme de Wick en m\'ecanique statistique}.
Nuclear Physics \textbf{15}, 89--91 (1960).
\href{https://doi.org/10.1016/0029-5582(60)90285-6}{doi:10.1016/0029-5582(60)90285-6}.

\bibitem{Pedra2008}
W.~A.~de S.~Pedra and M.~Salmhofer,
\emph{Determinant bounds and the Matsubara UV problem of many-fermion systems}.
Communications in Mathematical Physics \textbf{282}, 797--818 (2008).
\href{https://doi.org/10.1007/s00220-008-0463-z}{doi:10.1007/s00220-008-0463-z}.

\bibitem{Si2001}
Q.~Si, S.~Rabello, K.~Ingersent and J.~L.~Smith,
\emph{Locally critical quantum phase transitions in strongly correlated metals}.
Nature \textbf{413}, 804--808 (2001).
\href{https://doi.org/10.1038/35101507}{doi:10.1038/35101507}.

\bibitem{Saremi2011}
S.~Saremi, P.~A.~Lee and T.~Senthil,
\emph{Unifying Kondo coherence and antiferromagnetic ordering in the honeycomb lattice}.
Physical Review B \textbf{83}, 125120 (2011).
\href{https://doi.org/10.1103/PhysRevB.83.125120}{doi:10.1103/PhysRevB.83.125120}.

\bibitem{Miyake2013}
H.~Miyake, G.~A.~Siviloglou, C.~J.~Kennedy, W.~C.~Burton and W.~Ketterle,
\emph{Realizing the Harper Hamiltonian with laser-assisted tunneling in optical lattices}.
Physical Review Letters \textbf{111}, 185302 (2013);
Erratum, Physical Review Letters \textbf{111}, 199903 (2013).
\href{https://doi.org/10.1103/PhysRevLett.111.185302}{doi:10.1103/PhysRevLett.111.185302}.

\end{thebibliography}
\end{document}